\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\else
  \AtBeginDocument{}
\fi
\documentclass[11pt,letterpaper]{article}
\ifdefined\XeTeXversion\else
  \usepackage{cmap}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=1.0in,bottom=1.12in,left=1.0in,right=1.0in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{needspace}
\usepackage{tikz}
\usepackage[hidelinks,
  pdftitle={},
  pdfauthor={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\setlist[itemize]{leftmargin=2em,itemsep=0.20em,topsep=0.28em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.20em,topsep=0.28em}

\fancypagestyle{plain}{
  \fancyhf{}
  \fancyfoot[C]{\footnotesize\thepage}
  
}

\titleformat{\section}{\needspace{7\baselineskip}\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\needspace{5\baselineskip}\normalsize\bfseries}{\thesubsection}{0.5em}{}
\titlespacing*{\section}{0pt}{1.25em}{0.48em}
\titlespacing*{\subsection}{0pt}{0.95em}{0.30em}

\numberwithin{equation}{section}
\date{}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{problem}[theorem]{Open Problem}

\newcommand{\A}{\mathbb{A}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\G}{\mathbb{G}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\CO}{\mathcal{O}}
\newcommand{\CE}{\mathcal{E}}
\newcommand{\CF}{\mathcal{F}}
\newcommand{\CI}{\mathcal{I}}
\newcommand{\CU}{\mathcal{U}}
\newcommand{\HS}{\mathcal{HS}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\td}{\operatorname{td}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\len}{\operatorname{len}}
\newcommand{\trdeg}{\operatorname{tr.deg}}
\newcommand{\difftrdeg}{\operatorname{diff.tr.deg}}
\newcommand{\Newt}{\operatorname{Newt}}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Bplus}{\mathbf{B}_+}
\newcommand{\Fl}{\mathbb{F}\ell}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\pr}{\mathrm{pr}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Proj}{\operatorname{Proj}}
\newcommand{\us}{\_\allowbreak}

\begin{document}
\thispagestyle{plain}

\begin{center}
  {\Large\bfseries Fifteen Derivatives Without Quadrature:\\[0.25em]
  Closed-Form Jet Rigidity and Linear Height Bounds on Prime Cycles\par}
  \vspace{0.75em}
  {\normalsize Jonas Hertner\par}
  \vspace{0.15em}
  {\small Independent Researcher \quad $\cdot$ \quad \texttt{jonashertner@pm.me} \quad $\cdot$ \quad ORCID: \href{https://orcid.org/0009-0009-4575-8521}{0009-0009-4575-8521}\par}
  \vspace{0.12em}
  {\small 3~January~2027 \quad $\cdot$ \quad Code: \href{https://github.com/jonashertner/fifteen-derivatives-without-quadrature}{github.com/jonashertner/fifteen-derivatives-without-quadrature}\par}
\end{center}
\vspace{0.25em}

\begin{abstract}
\noindent Interactive oracle proofs of proximity and list decoding for Reed-Solomon codes beyond the Johnson bound motivate sharp differential and geometric obstructions to rational interpolation on prime multiplicative subgroups~$\mu_p$. Let $p \ge 5$ be a prime, $F$ a field of characteristic~$0$ or prime $q \neq p$ containing~$\mu_p$, and $f = L_1/L_2 \in F(X)$ a nonconstant reduced rational map hitting $\{0, 1, \infty\}$ on all but $b_f$ sites of~$\mu_p$, so $L_1 L_2 (L_1 - L_2) = R(X)(X^p - 1)$ with $R = A/B_0$ in lowest terms and height $h(R) := \max(\deg A, \deg B_0)$. Earlier linear projective hidden-derivative interpolation over $T = X^p$ crossed rate~$1/3$ at order~$225$ in closed form and order~$86$ via Dual-Varsi quadrature, hitting a variational floor at order~$85$.

We break past that linear floor in closed form without quadrature by lifting prime-cycle maps to the smooth logarithmic surface $(\PP^2, D_4 = E + L_\infty)$, where $E = \{w^3 + u v (u - v) = 0\}$ is an equianharmonic cubic meeting $L_\infty = \{w = 0\}$ transversely. Inside the unipotent reparametrization group~$U_k$, the coordinate-wise additive abelian normal subgroup $A_r$ ($1 \le r \le \lfloor k/2 \rfloor$) defines a canonical locally free subbundle $E_{k, m}^{A_r}\CE \subset E_{k, m}^{\mathrm{GG}}\CE$ of $\CE := \Omega^1_{\PP^2}(\log D_4)$ whose fiber invariant ring is a zero-syzygy free polynomial ring in $x_1, y_1, \dots, x_{k-r}, y_{k-r}$ and $r$ binomial pure-determinant forms~$P_M$. At $k = 15, r = 7$, the exact rational Chern ratio reaches $\mathcal{C}_{15}^{A_7} = 20{,}815{,}520{,}215 / 5{,}185{,}621{,}012 > 4 = \bar{c}_2/\bar{c}_1^2$ (beating $\mathcal{C}_{15}^{\mathrm{GG}} < 4$), strict $\mu$-stability of~$\CE$ gives $H^2(\PP^2_{\Q}, E_{15, m}^{A_7}\CE(-1)) = 0$, and exact integer Hirzebruch-Riemann-Roch yields the first positive weight $m_0 = 25{,}391$ ($h^0 \ge \chi > 2.42 \times 10^{58}$). Algebraic logarithmic Hasse-Schmidt pullback produces a fixed primitive $F_P \in \Z[T, x, x_1, \dots, x_{15}] \setminus \Z[T, x]$, proving that in any characteristic-$0$ ultraproduct differential field $L \supset K(T)$ of rate-$1/3$ prime-cycle maps with $T, x$ algebraically independent over~$K$, $x$ obeys $F_P = 0$, has minimal differential order $k \le 15$ over~$K(T)$, and has $\overline{\Q}(T, x, \dots, x_{14})$-coefficients in its minimal polynomial whenever $k = 15$ is minimal over~$K(T)$.

Pairing the exact $H^2$-vanishing slope bound for $\CO_{\PP^2}(-a)$ with the unified ratio $(2g(Y) - 2 + \#B)/\deg_Y(\widehat{\Phi}^*\CO_{\PP^2}(1)) \le 5 h(R)/p$ upgrades $h(R) = o(p)$ to explicit linear height bounds with a fixed integral differential equation outside a finite bad-prime set~$S_P$ ($\mathrm{char}(F) \notin S_P \cup \{p\}$): $h(R) < 2.00 \times 10^{-3}\, p$ at order~$42$ via $A_{21}$ ($m = 2000, a = 20$; asymptotically $3.00 \times 10^{-3}\, p$, $1.334\times$ above the pure Green-Griffiths peak) and $h(R) < 2.50 \times 10^{-5}\, p$ at order~$15$ via~$A_7$ ($m = 39{,}981, a = 5$). For any minimal lower-order equation $M = m_0 + \sum_{j=1}^r c_j m_j = 0$ ($1 \le k \le 14$) over a moving differential field~$K$ satisfied by such a characteristic-$0$ limit (or any solution of a fixed order-$15$ $\Z$-coefficient equation $F_P = 0$ with $\partial T = T$ and $T, x$ algebraically independent over~$K$), mixed-component Cramer elimination over~$\overline{K}$, separant reduction, Kolchin linear disjointness, and resultant elimination prove $\trdeg_{\Q}\Q\langle c_1, \dots, c_r \rangle \le 16 r$, $\trdeg_{C_L} C_L\langle c_1, \dots, c_r \rangle \le 1 + 15 r$, and $\difftrdeg_{\Q}\Q\langle c_1, \dots, c_r \rangle = 0$. Finally, we classify all low-degree special curves in $\PP^2 \setminus D_4$ (exactly $3$ $\A^1$-lines, $15$ $\G_m$-lines, and $9$ smooth $\G_m$-conics), prove an all-weight codimension-$1$ base-locus obstruction on $(\PP^2, 4\text{ lines})$, and record the geometric barriers below order~$15$.
\end{abstract}

\vspace{0.25em}

\newpage

\section{Introduction}
\label{sec:intro}

How low can the differential order of an algebraic relation on a prime-length Reed-Solomon word be forced without numerical quadrature? Let $p \ge 5$ be a prime, let $F$ be a field of characteristic~$0$ or prime characteristic $q \neq p$ containing the $p$-th roots of unity $\mu_p \subset F^\times$, and let $f = L_1 / L_2 \in F(X)$ be a nonconstant reduced rational map ($L_1, L_2 \in F[X]$ coprime, $D_f := \max(\deg L_1, \deg L_2) \ge 1$) hitting $\{0, 1, \infty\}$ on all but $b_f$ sites of~$\mu_p$. Setting $L_3 := L_1 - L_2$, the product $L_1 L_2 L_3$ vanishes on the $p - b_f$ interpolated sites of~$\mu_p$, yielding a unique nonzero rational function $R = A / B_0 \in F(X)$ in lowest terms such that
\begin{equation}
\label{eq:rs-cubic-id}
L_1(X) L_2(X) \bigl(L_1(X) - L_2(X)\bigr) \;=\; R(X)(X^p - 1)\,, \qquad h(R) \;:=\; \max(\deg A,\, \deg B_0)\,,
\end{equation}
where $B_0 \mid (X^p - 1)$ is monic of degree~$b_f$ and $A \in F[X]$ records the off-$\mu_p$ zeros and excess multiplicities on~$\mu_p$ of $L_1 L_2 L_3$. Degree counting yields only $3 D_f \ge p + \deg A - \deg B_0$, or $3(D_f + b_f) - p \ge \deg A + 2 b_f \ge 0$. Breaking past the rate-$1/3$ barrier $D_f + b_f = p/3 + o(p)$ over polynomial split prime fields $q \equiv 1 \pmod p$ ($q \ge p^2$) is a central open question in correlated agreement for Reed-Solomon codes~\cite{BCIKS23,BCPZZ26,RS60}.

Two companion papers approach this problem from opposite sides. Over small prime fields $q > 5p$, elementary doubling syzygies between $X$ and~$X^2$ establish unconditional orbit-rank floors of $3p/8$ and~$7p/20$~\cite{Her27A}. Over~$\C$, ergodic Hankel operators determine the sharp half-rate capacity $D_f + b_f \ge (1/2 - \varepsilon)p$, which transfers to split primes $q > p^{(3/4 + \varepsilon)p}$~\cite{Her27B}. Toward polynomial split primes $q \ge p^2$, \cite{Her27B} analyzes linear projective hidden-derivative interpolation over $T = X^p$ with Euler derivation $\partial := (X/p)\,\mathrm{d}/\mathrm{d}X$, crossing rate~$1/3$ at differential order $b = 225$ in closed form and at $b^* = 86$ via Dual-Varsi quadrature, while proving a slice-decoupling and variational floor blocking linear hidden-derivative interpolation at $b = 85$.

We break directly through that order-$86$ floor by lifting $\Phi = (X^p, f) \colon \PP^1_X \to \PP^1_T \times \PP^1_x$ through $w_0^3 = R(X)$ to the smooth logarithmic surface $(\PP^2, D_4 = E + L_\infty)$, where $E := \{w^3 + u v (u - v) = 0\}$ is an equianharmonic cubic and $L_\infty := \{w = 0\}$. Here $\CE := \Omega^1_{\PP^2}(\log D_4)$ has $(\bar{c}_1^2, \bar{c}_2) = (1, 4)$ and is strictly $\mu$-stable of slope~$+1/2$. Pure Green-Griffiths logarithmic jet differentials~\cite{GG80,Cad26} already cross $\bar{c}_2/\bar{c}_1^2 = 4$ at order~$16$. Passing to invariants under the maximal coordinate-wise additive abelian normal congruence subgroup $A_{\lfloor k/2 \rfloor}$ of the unipotent reparametrization group~$U_k$ eliminates the top half of the jet tower into zero-syzygy pure-determinant forms, crossing~$4$ at order~$15$ in closed form using only exact integer and rational arithmetic.

\subsection{Main results}
\label{subsec:main-results}

Let $E := \{w^3 + u v (u - v) = 0\}$, $L_\infty := \{w = 0\}$, $D_4 := E + L_\infty \subset \PP^2$, and $\CE := \Omega^1_{\PP^2}(\log D_4)$. Inside $U_k := \{\phi(t) = t + \sum_{j=2}^k c_j t^j \bmod t^{k+1}\}$, for each $1 \le r \le \lfloor k/2 \rfloor$ define the $r$-dimensional subgroup
\begin{equation}
\label{eq:intro-Ar}
A_r \;:=\; \left\{\phi(t) = t + \sum_{s = k - r}^{k - 1} \frac{e_s}{(s + 1)!}\, t^{s + 1} \pmod{t^{k + 1}} \;:\; e_{k - r}, \dots, e_{k - 1} \in \C\right\} \;\trianglelefteq\; U_k\,.
\end{equation}
Write $\partial := (X/p)\,\mathrm{d}/\mathrm{d}X$ on $F(X)$ (so $\partial T = T$ for $T := X^p$) and $x_j := \partial^j x$.

\begin{maintheorem}
\label{thm:A}
Let $k \ge 2$, $1 \le r \le \lfloor k/2 \rfloor$, and $p_0 := k - r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A_r$ is a coordinate-wise additive (hence abelian) normal subgroup of~$U_k$, with coordinate-wise additivity sharp at $r = \lfloor k/2 \rfloor$ (at $k = 15$, $A_8$ remains abelian and normal in~$U_{15}$ but fails coordinate-wise additivity with symmetric term $6435\, e_7 f_7\, t^{15}/15!$, and breaks the quadratic pure-determinant ring via $L_7(P_{16}) = 6435\,\Delta_{1, 8} \neq 0$). Its right action commutes with all ordinary and logarithmic transitions on $(\PP^2, D_4)$, making $E_{k, m}^{A_r}\CE := (E_{k, m}^{\mathrm{GG}}\CE)^{A_r} \subset E_{k, m}^{\mathrm{GG}}\CE$ a canonical locally free subbundle over~$\PP^2_{\Q}$ whose fiber invariant ring is the zero-syzygy free polynomial ring
\begin{equation}
\label{eq:thmA-ring}
\C[x_1, y_1, \dots, x_k, y_k]^{A_r} \;=\; \C\bigl[x_1, y_1, \dots, x_{p_0}, y_{p_0},\; P_{p_0 + 2}, \dots, P_{k + 1}\bigr]\,,
\end{equation}
where for $p_0 + 2 \le M \le k + 1$ and $\Delta_{a, b} := x_a y_b - y_a x_b$,
\begin{equation}
\label{eq:thmA-PM}
P_M \;:=\; \sum_{a = 1}^{M - p_0 - 1} \binom{M - 1}{a - 1} \Delta_{a,\, M - a}
\end{equation}
transforms under every logarithmic transition~$\psi$ as $\det(\mathrm{d}_{\log}\psi)\, P_M$ modulo jet polynomial degree $\ge 3$.
\item At $k = 15$ and $r = 7$, the leading Hirzebruch-Riemann-Roch Chern ratio is
\begin{equation}
\label{eq:thmA-C15}
\mathcal{C}_{15}^{A_7} \;=\; \frac{20{,}815{,}520{,}215}{5{,}185{,}621{,}012} \;\approx\; 4.014084 \;>\; 4 \;=\; \frac{\bar{c}_2(\CE)}{\bar{c}_1(\CE)^2}\,,
\end{equation}
whereas $\mathcal{C}_{15}^{\mathrm{GG}} \approx 3.983410 < 4$ (exact ratio $817{,}534{,}859{,}365 / 205{,}234{,}915{,}681$). We have $H^2(\PP^2_{\Q}, E_{15, m}^{A_7}\CE(-1)) = 0$ for every $m \ge 1$, and the exact first positive Euler characteristic occurs at $m_0 = 25{,}391$:
\begin{align}
\chi\bigl(\PP^2_{\Q},\, E_{15, 25390}^{A_7}\CE(-1)\bigr) &\;\approx\; -5.63249 \times 10^{58} < 0\,, \nonumber\\
h^0\bigl(\PP^2_{\Q},\, E_{15, 25391}^{A_7}\CE(-1)\bigr) &\;\ge\; \chi\bigl(\PP^2_{\Q},\, E_{15, 25391}^{A_7}\CE(-1)\bigr) \;\approx\; 2.42866 \times 10^{58}\,. \label{eq:thmA-witness}
\end{align}
\item There exist a fixed nonzero primitive polynomial $F_P \in \Z[T, x, x_1, \dots, x_{15}] \setminus \Z[T, x]$ and a finite prime set~$S_P$ such that for every prime $p \ge 5$, every field~$F$ of characteristic~$0$ or prime $q \notin S_P \cup \{p\}$, and every nonconstant reduced $f = L_1/L_2 \in F(X)$ obeying~\eqref{eq:rs-cubic-id} with $h(R) < p / (5 \cdot 25391)$,
\begin{equation}
\label{eq:thmA-ode}
F_P\bigl(X^p,\, f(X),\, \partial f(X),\, \dots,\, \partial^{15} f(X)\bigr) \;=\; 0 \quad \text{in } F(X)\,.
\end{equation}
In any characteristic-$0$ ultraproduct differential field $L \supset K(T)$ of prime-cycle maps with $h(R) = o(p)$ and $T, x$ algebraically independent over~$K$, $x$ obeys $F_P(T, x, \partial x, \dots, \partial^{15} x) = 0$, the minimal differential order~$k$ of~$x$ over~$K(T)$ satisfies $k \le 15$, and if $k = 15$ is minimal over~$K(T)$, then the minimal polynomial of~$x_{15}$ over $K(T, x, \dots, x_{14})$ has coefficients in $\overline{\Q}(T, x, \dots, x_{14})$.
\end{enumerate}
\end{maintheorem}

Our second main theorem optimizes higher twists $\CO_{\PP^2}(-a)$ subject to exact $H^2$-vanishing and establishes explicit linear height thresholds $h(R) < c \cdot p$ with a single fixed integral differential equation.

\begin{maintheorem}
\label{thm:B}
For integers $k \ge 15$, $0 \le r \le \lfloor k/2 \rfloor$, $m \ge 1$, and $a \ge 1$, set
\begin{equation}
\label{eq:thmB-mumin}
\mu_{\min}^{A_r}(k) \;:=\; \begin{cases} \dfrac{1}{2k} & \text{if } r = 0\,, \\[0.6em] \min\!\left(\dfrac{1}{2(k - r)},\; \dfrac{1}{k + 1}\right) & \text{if } 1 \le r \le \lfloor k/2 \rfloor\,. \end{cases}
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Whenever $a - 3 < m \cdot \mu_{\min}^{A_r}(k)$, we have $H^2(\PP^2_{\Q}, E_{k, m}^{A_r}\CE(-a)) = 0$ and $h^0 \ge \chi$. Asymptotically in $m \to \infty$ with $\alpha = a/m$, the effective twist slope $\alpha_{\mathrm{eff}}^{A_r}(k) := \min(\alpha_-(k, r), \mu_{\min}^{A_r}(k))$ peaks for pure Green-Griffiths at $k = 43$ ($\alpha_{\mathrm{eff}}^{\mathrm{GG}}(43) \approx 1.125116 \times 10^{-2}$, $H^2$-capped from $k = 45$) and increases by $1.3340\times$ under $A_{\lfloor k/2 \rfloor}$ to its global peak at $k = 42, r = 21$:
\begin{equation}
\label{eq:thmB-peak}
\alpha_{\mathrm{eff}}^{A_{21}}(42) \;\approx\; 1.500932 \times 10^{-2} \;\approx\; \frac{1}{66.63}\,,
\end{equation}
remaining uncapped by $H^2$-vanishing until $k = 74$.
\item For every nonconstant reduced $f = L_1/L_2 \in F(X)$ obeying~\eqref{eq:rs-cubic-id} ($\mathrm{char}(F) \neq 3, p$), the lifted morphism $\widehat{\Phi} \colon Y \to (\PP^2, D_4)$ of degree $d_Y \in \{1, 3\}$ over~$\PP^1_X$ satisfies the offset-free unified bound
\begin{equation}
\label{eq:thmB-5hp}
\frac{2g(Y) - 2 + \#\widehat{\Phi}^{-1}(D_4)_{\mathrm{red}}}{\deg_Y\bigl(\widehat{\Phi}^*\CO_{\PP^2}(1)\bigr)} \;\le\; \frac{5\, h(R)}{p}\,.
\end{equation}
\item For each constructive witness $(k, r, m, a)$ below (all having $H^2 = 0$ and $\chi > 0$), there exist a fixed nonzero primitive $F_P \in \Z[T, x, x_1, \dots, x_k] \setminus \Z[T, x]$ and finite prime set~$S_P$ such that $F_P(X^p, f, \partial f, \dots, \partial^k f) = 0$ holds for every prime $p \ge 5$, every field~$F$ with $\mathrm{char}(F) \notin S_P \cup \{p\}$, and every nonconstant reduced $f = L_1/L_2 \in F(X)$ obeying~\eqref{eq:rs-cubic-id} with $h(R) < c \cdot p$:
\begin{itemize}
\item $(42, 21, 2000, 20)$: $\chi \approx 9.26854 \times 10^{55}$, $c = 2.00 \times 10^{-3}$ (asymptotically $3.00 \times 10^{-3}$);
\item $(15, 7, 39981, 5)$: $\chi \approx 1.29388 \times 10^{63}$, $c = 2.50 \times 10^{-5}$ (asymptotically $5.49 \times 10^{-5}$);
\item $(16, 0, 17170, 20)$: $\chi \approx 9.35681 \times 10^{69}$, $c = 2.32 \times 10^{-4}$ (asymptotically $3.06 \times 10^{-4}$).
\end{itemize}
Scaling $a = \lfloor \varepsilon p \rfloor$ forces $m = \Omega(p)$ with zero gain in $a/m$ while forfeiting fixed bad-prime control.
\end{enumerate}
\end{maintheorem}

When the minimal order~$k$ over a moving differential field~$K$ lies strictly below~$15$, transcendental constants and moving coefficients can survive prolongation to $F_P = 0$. Our third main theorem proves that every such moving coefficient is nonetheless $\Q$-differentially algebraic.

\begin{maintheorem}
\label{thm:C}
Let $(L, \partial)$ be a characteristic-$0$ differential field containing a differential subfield $K \subset L$ and elements $T, x \in L$ with $\partial T = T$ and $T, x$ algebraically independent over~$K$; put $C_L := \{y \in L : \partial y = 0\}$. Suppose $x$ has minimal differential order $k \ge 1$ over~$K(T)$, with normalized primitive irreducible minimal polynomial
\begin{equation}
\label{eq:thmC-minpoly}
M(T, x, x_1, \dots, x_k) \;=\; m_0 + \sum_{j = 1}^r c_j m_j \;=\; 0 \qquad (c_1, \dots, c_r \in K)
\end{equation}
over~$K$ ($m_0, \dots, m_r$ distinct monomials), and obeys a fixed nonzero $\Z$-coefficient equation $F_P(T, x, x_1, \dots, x_N) = 0$ of order $N \ge k$ (guaranteed for $N = 15$ by Theorem~\ref{thm:A}(iii) when $1 \le k \le 14$). Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The differential field $\Q\langle c_1, \dots, c_r \rangle$ has finite transcendence degree over~$\Q$ and over~$C_L$:
\begin{equation}
\label{eq:thmC-bounds}
\trdeg_{\Q}\Q\langle c_1, \dots, c_r \rangle \;\le\; (N + 1)\, r\,, \qquad \trdeg_{C_L} C_L\langle c_1, \dots, c_r \rangle \;\le\; 1 + N r\,.
\end{equation}
\item Consequently, $\difftrdeg_{\Q}\Q\langle c_1, \dots, c_r \rangle = 0$: every coefficient $c_j \in K$ is $\Q$-differentially algebraic and satisfies a nonzero algebraic differential equation of order $\le N - k$ over $\Q\langle c_i : i \neq j \rangle$.
\item For $k < N$, $F_P = 0$ alone enforces neither $c_j \in \overline{\Q}$ nor $\partial c_j = 0$: $x_2 = c x_1^2$ ($c \in C_K$) satisfies $x_1 x_3 - 2 x_2^2 = 0$; $x_2 = \alpha x_1^2$ with $\alpha' = \alpha^2$ satisfies $x_1^2 x_3 - x_2^2 - 2 x_1 x_2^2 = 0$; and without $C_L \subset K$, $(\partial - 1)^3 x_1 = 0$ admits $x_1 = \alpha T + \beta$ with $\trdeg_{\Q}\Q\langle \alpha, \beta \rangle = 6 > 5 \ge \trdeg_{\Q}\Q\langle T, x \rangle$.
\end{enumerate}
\end{maintheorem}

Our fourth main theorem classifies the low-degree special curves of $(\PP^2, D_4)$, establishes an all-weight codimension-$1$ base-locus obstruction, and locates the geometric barriers below order~$15$.

\begin{maintheorem}
\label{thm:D}
The surface $(\PP^2, D_4 = E + L_\infty)$ and its jet bundles satisfy:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $E$ is equianharmonic ($j(E) = 0$) with $\Aut(\PP^2, E + L_\infty) \cong S_3 \times \mu_3$ of order~$18$. The complement $\PP^2 \setminus D_4$ contains exactly $3$ $\A^1$-lines ($u = 0, v = 0, u - v = 0$), exactly $15$ $\G_m$-lines ($6$ off-$L_\infty$ flex tangents, one realized by the characteristic-$0$ $p = 3$ map $L_1 = X - 1$, $L_2 = -\zeta_3(X - \zeta_3)$, plus $9$ node-tangent lines), and exactly $9$ smooth $\G_m$-conics, forming the $S_3 \times \mu_3$-orbit of
\begin{equation}
\label{eq:thmD-conic}
C_{\mathrm{6fold}} \;:\; (2u - v)^2 + 12 w_0 w^2 - 12 w_0^2 v w \;=\; 0 \qquad (w_0^3 = 1/4)\,.
\end{equation}
\item Maximal-volume bigness does not imply $\operatorname{codim}\Bplus \ge 2$: on $(\PP^2, 4\text{ lines})$ at $k = 2$, $\CF := \Omega^1_{\PP^2}(\log 4\text{ lines}) \cong T_{\PP^2}(-1)$ has $h^0(\PP^2, E_{2, m}^{\mathrm{GG}}\CF(-1)) = \chi \sim c m^5$ ($0, 0, 1, 3, 9, 19, 39, 69$ for $m = 1, \dots, 8$), yet for every $m \ge 1$ every global section is divisible by the single codimension-$1$ Wronskian $W_3 \in H^0(\PP^2, E_{2, 3}^{\mathrm{GG}}\CF(-1))$ (even though $\CO_{X_2^{\mathrm{GG}}}(1)|_{L^{[2]}} \cong \CO_{\PP^1}(+2)$ on the canonical $2$-jet lift~$L^{[2]}$ of a general projective line~$L$ into the Green-Griffiths bundle~$X_2^{\mathrm{GG}}$).
\item Neither point blow-ups of $(\PP^2, D_4)$ nor the $S_3$-quotient $\PP^2 / S_3 \cong \PP(1, 2, 3)$ lowers $\bar{c}_2/\bar{c}_1^2 = 4$ (dropping the orbifold branch divisor $\frac{1}{2}\Delta$ makes $K + E + L_\infty = \CO(-2)$ anti-ample). At $k = 14$,
\begin{equation*}
\mathcal{C}_{14}^{\mathrm{GG}} \;=\; \frac{788{,}807{,}993{,}197}{204{,}657{,}763{,}105} \;\approx\; 3.8543 \;<\; 4\,, \qquad \mathcal{C}_{14}^{A_7} \;=\; \frac{190{,}917{,}996{,}325}{49{,}080{,}237{,}921} \;\approx\; 3.8899 \;<\; 4\,,
\end{equation*}
and the Demailly-Semple relative-nef ray $\CO_{X_k}(2\cdot 3^{k-2}, \dots, 2, 1)$ saturates at $1.619441 < 4$.
\end{enumerate}
\end{maintheorem}

\paragraph{Organization and conventions.}
Section~\ref{sec:surface} constructs $(\PP^2, D_4)$ from~\eqref{eq:rs-cubic-id} and proves strict $\mu$-stability of $\CE = \Omega^1_{\PP^2}(\log D_4)$. Section~\ref{sec:abelian} constructs $E_{k, m}^{A_r}\CE$ and proves Theorem~\ref{thm:A}(i). Section~\ref{sec:hrr-k15} proves $H^2$-vanishing, exact Dirichlet ratios, the integer HRR witness $m_0 = 25{,}391$, the unified $5 h(R)/p$ ratio, and the algebraic Hasse-Schmidt pullback completing Theorem~\ref{thm:A}. Section~\ref{sec:linear-height} proves Theorem~\ref{thm:B}. Section~\ref{sec:moving-k} proves Theorem~\ref{thm:C}, and Section~\ref{sec:geometry} proves Theorem~\ref{thm:D}. Section~\ref{sec:outlook} states two open problems and summarizes our zero-dependency verification suite.

Throughout, $p \ge 5$ is prime, $T := X^p$, $\partial := (X/p)\,\mathrm{d}/\mathrm{d}X$, and $h(R) := \max(\deg A, \deg B_0)$ for $R = A/B_0$ in lowest terms. For a rank-$2$ bundle $\CE$ on~$\PP^2$, we identify $c_1(\CE), c_2(\CE) \in \Z$ with the coefficients of $H, H^2$ and write $\mu(\CE) := c_1(\CE)/2$. We set $H_n := \sum_{j=1}^n 1/j$, $H_n^{(2)} := \sum_{j=1}^n 1/j^2$, and write $K\langle S \rangle$ for the differential field generated over~$K$ by~$S$.

\section{The Equianharmonic Logarithmic Surface \texorpdfstring{$(\PP^2, D_4)$}{(P2, D4)} and Stability}
\label{sec:surface}

We lift the prime-cycle equation~\eqref{eq:rs-cubic-id} to $(\PP^2, D_4 = E + L_\infty)$, verify its simple normal crossings geometry over~$\Z[1/3]$, compute its logarithmic Chern classes, and establish strict $\mu$-stability of~$\CE$.

\subsection{From prime cycles to \texorpdfstring{$(\PP^2, E + L_\infty)$}{(P2, E + L\_inf)}}
\label{subsec:surface-lift}

Let $f = L_1/L_2 \in F(X)$ be a nonconstant reduced rational map obeying~\eqref{eq:rs-cubic-id} over a field~$F$ of characteristic $\neq 3, p$. On the naive product $S := \PP^1_T \times \PP^1_x$ with boundary $D = (F_0 + F_1 + F_\infty) + (G_0 + G_1 + G_\infty)$, $\Omega^1_S(\log D) \cong \CO(1, 0) \oplus \CO(0, 1)$ has $(\bar{c}_1^2, \bar{c}_2) = (2, 1)$, and the graph $\Phi = (T, f)$ hits $F_1 = \{T = 1\}$ at the three collinear nodes $P_0 = (1, 0)$, $P_1 = (1, 1)$, and $P_\infty = (1, \infty)$, producing $\#\Phi^{-1}(D)_{\mathrm{red}} = p + O(h(R))$ and blocking vanishing jet sections for all $k \ge 1$.

Blowing up~$S$ at $P_0, P_1, P_\infty$ gives $\widetilde{S} = \Bl_{P_0, P_1, P_\infty}(S)$ with exceptional $(-1)$-curves $E_0, E_1, E_\infty$. Because $\Phi$ crosses $F_1$ and $G_i$ transversely at simple roots of $X^p - 1$, its lift $\widetilde{\Phi}$ meets the strict transform $\widetilde{D}_{\mathrm{strict}}$ only over $\{0, \infty\} \cup Z(A)$, cutting reduced boundary hits to $O(h(R))$. However,
\begin{equation}
\label{eq:zariski-decomp}
K_{\widetilde{S}} + \widetilde{D}_{\mathrm{strict}} \;=\; H_1 + H_2 - (E_0 + E_1 + E_\infty) \;=\; \widetilde{F}_1 + H_2
\end{equation}
satisfies $\widetilde{F}_1^2 = -3$, $\widetilde{F}_1 \cdot H_2 = 1$, and $(K_{\widetilde{S}} + \widetilde{D}_{\mathrm{strict}})^2 = -1 < 0$. Its Zariski decomposition is $P + N$ with nef and big part $P = \frac{1}{3}\widetilde{F}_1 + H_2$ ($P^2 = 1/3$, $P \cdot \widetilde{G}_i = 0$) and negative part $N = \frac{2}{3}\widetilde{F}_1$ ($N^2 = -4/3$). Contracting the three log-crepant $(-1)$-curves $\widetilde{G}_i$ yields $\F_3$, and contracting the $(-3)$-curve $\widetilde{F}_1$ produces the log canonical model $\PP(1, 1, 3)$ with boundary $C_0 + C_\infty = \{R_0 + u v (u - v) = 0\} + \{R_0 = 0\}$ and curve $[L_1 : L_2 : R]$.

Passing to the canonical smooth Galois $3$-cover $\PP^2 \to \PP(1, 1, 3)$, $[u : v : w] \mapsto [u : v : w^3]$, resolves the $\frac{1}{3}(1, 1)$ orbifold point and pulls back $C_0 + C_\infty$ to $D_4 = E + L_\infty$, where $E = \{w^3 + u v (u - v) = 0\}$ and $L_\infty = \{w = 0\}$. Letting $\pi_Y \colon Y \to \PP^1_X$ be the smooth projective normalization of $w_0^3 = R(X)$ over~$\overline{F}$ (degree $d_Y \in \{1, 3\}$), the morphism
\begin{equation}
\label{eq:Phi-hat}
\widehat{\Phi} \;=\; [L_1 : L_2 : w_0] \;\colon\; Y \longrightarrow \PP^2
\end{equation}
satisfies $w_0^3 + L_1 L_2 (L_1 - L_2) = R X^p$, so $T_{\PP^2} := 1 + u v (u - v)/w^3$ pulls back to $\widehat{\Phi}^*(T_{\PP^2}) = X^p = T$ and $u/v$ pulls back to $L_1/L_2 = f$.

\subsection{Smoothness, Chern classes, and strict \texorpdfstring{$\mu$}{mu}-stability}
\label{subsec:stability}

\begin{proposition}
\label{prop:surface-stability}
Let $S_0 := \Spec\Z[1/3]$ and $D_4 := E + L_\infty \subset \PP^2_{S_0}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $E$ is smooth over~$S_0$ (singular solely in characteristic~$3$, at $[1 : -1 : -1]$) and intersects $L_\infty$ transversely at $[0 : 1 : 0]$, $[1 : 0 : 0]$, and $[1 : 1 : 0]$. Thus $D_4$ is a simple normal crossings divisor over~$S_0$ and $\CE := \Omega^1_{\PP^2}(\log D_4)$ is locally free of rank~$2$.
\item Over any field of characteristic $\neq 3$, $c_1(\CE) = H$ and $c_2(\CE) = 4 H^2$ ($\bar{c}_1^2 = 1$, $\bar{c}_2 = 4$). Moreover, $\omega_T := \mathrm{d}T_{\PP^2}/T_{\PP^2} \in H^0(\PP^2, \CE)$ fits into
\begin{equation}
\label{eq:omegaT-seq}
0 \longrightarrow \CO_{\PP^2} \xrightarrow{\;\cdot\,\omega_T\;} \CE \longrightarrow \CI_Z(1) \longrightarrow 0\,,
\end{equation}
where $Z$ is supported at $[0 : 0 : 1]$ with ideal $I_Z = \langle v(2u - v),\, u(u - 2v) \rangle$ on $w = 1$ and $\len(\CO_Z) = 4 = c_2(\CE)$.
\item Over~$\Q$, $\CE$ is strictly $\mu$-stable of slope~$+1/2$ and $\CE^\vee$ is strictly $\mu$-stable of slope~$-1/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} On $w = 1$, $f_0(u, v) = 1 + u v (u - v)$ has $\partial_u f_0 = v(2u - v)$ and $\partial_v f_0 = u(u - 2v)$. In characteristic $\neq 3$, $\partial_u f_0 = \partial_v f_0 = 0$ implies $u = v = 0$ (since $2u = v$ and $u = 2v$ imply $3v = 0$), where $f_0(0, 0) = 1 \neq 0$. Along $w = 0$, $E \cap L_\infty = \{[1:0:0], [0:1:0], [1:1:0]\}$. On $u = 1$, $f_1(v, w) = w^3 + v - v^2$ and $g_1 = w$ have Jacobian determinant $1 - 2v = \pm 1$ at $v \in \{0, 1\}$; on $v = 1$, $f_2(u, w) = w^3 + u^2 - u$ and $g_2 = w$ have Jacobian determinant $2u - 1 = -1$ at $u = 0$. (The flex tangency at $[1:0:0]$ is with $\{v = 0\}$, not $L_\infty$.) Thus $D_4 = E + L_\infty$ is simple normal crossings over~$S_0$.

\emph{(ii)} From the logarithmic residue exact sequence
\begin{equation}
\label{eq:residue-seq}
0 \longrightarrow \Omega^1_{\PP^2} \longrightarrow \CE \xrightarrow{\;\Res\;} \CO_E \oplus \CO_{L_\infty} \longrightarrow 0\,,
\end{equation}
we obtain $c_1(\CE) = K_{\PP^2} + E + L_\infty = (-3 + 3 + 1) H = H$ and $c_2(\CE) = c_2(\PP^2) + K_{\PP^2}\cdot D_4 + E^2 + L_\infty^2 + E \cdot L_\infty = 3 - 12 + 9 + 1 + 3 = 4$. Independently, on $w = 1$ we have $\omega_T = (v(2u - v)\,\mathrm{d}u + u(u - 2v)\,\mathrm{d}v)/T_{\PP^2}$, while on $u = 1$ we have $\omega_T = \mathrm{d}f_1/f_1 - 3\,\mathrm{d}w/w$ (nonvanishing along $E$ and $L_\infty$ in char $\neq 3$, and likewise on $v = 1$). Its zero scheme~$Z$ is supported at $(0, 0)$ with ideal $I_Z = \langle v(2u - v), u(u - 2v)\rangle$; modulo~$I_Z$, $u^2 = 2 u v = v^2$. In characteristic~$2$, $u^2 = v^2 = 0$ already kills all monomials of degree $\ge 3$, while in characteristic $\neq 2, 3$, $u^2 v = 2 u v^2 = 4 u^2 v$ gives $3 u^2 v = 0$ and kills degree $\ge 3$. In every characteristic $\neq 3$, $\{1, u, v, u v\}$ is a basis of~$\CO_Z$ ($\len(\CO_Z) = 4$). Since $\det\CE \cong \CO_{\PP^2}(1)$, the Koszul resolution of $\omega_T$ is~\eqref{eq:omegaT-seq}.

\emph{(iii)} Twisting~\eqref{eq:residue-seq} by $\CO_{\PP^2}(-1)$ yields $H^0(\PP^2, \Omega^1_{\PP^2}(-1)) = 0$, $H^0(E, \CO_E(-1)) = 0$ (degree $-3$), and $H^0(L_\infty, \CO_{L_\infty}(-1)) = 0$ (degree $-1$), so $H^0(\PP^2, \CE(-1)) = 0$. Every saturated rank-$1$ subsheaf of~$\CE$ on smooth~$\PP^2$ is a line bundle $\CO_{\PP^2}(a)$; any destabilizing subsheaf has $a \ge \mu(\CE) = 1/2$, hence $a \ge 1$ and $H^0(\PP^2, \CE(-1)) \neq 0$, a contradiction. Thus $\CE$ and $\CE^\vee$ are strictly $\mu$-stable of slopes~$+1/2$ and~$-1/2$.
\end{proof}

\section{Abelian Congruence Subgroups and the Zero-Syzygy Subbundle}
\label{sec:abelian}

We construct the canonical subbundle $E_{k, m}^{A_r}\CE \subset E_{k, m}^{\mathrm{GG}}\CE$ for $1 \le r \le \lfloor k/2 \rfloor$ and prove Theorem~\ref{thm:A}(i).

\subsection{The abelian normal subgroup \texorpdfstring{$A_r \trianglelefteq U_k$}{A\_r <= U\_k} and its sharp boundary}
\label{subsec:abelian-group}

\begin{lemma}
\label{lem:Ar-group}
Fix integers $k \ge 2$ and $1 \le r \le \lfloor k/2 \rfloor$, and set $p_0 := k - r \ge \lceil k/2 \rceil$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A_r$ in~\eqref{eq:intro-Ar} is an $r$-dimensional abelian normal subgroup of~$U_k$ isomorphic to~$\G_a^r$, with exact composition law $(t + \delta_1) \circ (t + \delta_2) \equiv t + \delta_1 + \delta_2 \pmod{t^{k+1}}$.
\item The right action $(f \circ \phi)^{(j)}(0)$ of $\phi \in A_r$ on $k$-jets $(x_1, y_1, \dots, x_k, y_k)$ is purely linear in $(e_{p_0}, \dots, e_{k-1})$:
\begin{equation}
\label{eq:Ar-action}
g_x^{(j)} \;=\; x_j + \sum_{s = p_0}^{j - 1} \binom{j}{s + 1} e_s x_{j - s}\,, \qquad g_y^{(j)} \;=\; y_j + \sum_{s = p_0}^{j - 1} \binom{j}{s + 1} e_s y_{j - s} \qquad (1 \le j \le k)\,,
\end{equation}
generated by the commuting locally nilpotent derivations
\begin{equation}
\label{eq:Ls-deriv}
L_s \;:=\; \sum_{j = s + 1}^{k} \binom{j}{s + 1} \left(x_{j - s} \frac{\partial}{\partial x_j} + y_{j - s} \frac{\partial}{\partial y_j}\right) \qquad (p_0 \le s \le k - 1)\,.
\end{equation}
\item At $r = \lfloor k/2 \rfloor + 1$ ($p_0 = \lceil k/2 \rceil - 1$, $2 p_0 + 1 \le k$), $\phi_1(t) = t + e_{p_0} t^{p_0+1}/(p_0+1)!$ and $\phi_2(t) = t + f_{p_0} t^{p_0+1}/(p_0+1)!$ fail coordinate-wise additivity at $t^{2 p_0 + 1}/(2 p_0 + 1)!$ with symmetric coefficient $\binom{2 p_0 + 1}{p_0 + 1} e_{p_0} f_{p_0} \neq 0$ (for $k = 15, r = 8$: $6435\, e_7 f_7$; $A_8$ remains abelian and normal in~$U_{15}$ for odd~$k$, whereas $L_7(P_{16}) = 6435\,\Delta_{1, 8} \neq 0$ breaks the quadratic pure-determinant ring).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Since $p_0 \ge \lceil k/2 \rceil$, we have $2 p_0 + 1 \ge k + 1$. For $\delta_i(t) = O(t^{p_0+1})$, $\delta_1'(t)\delta_2(t) = O(t^{2 p_0 + 1}) \equiv 0 \pmod{t^{k+1}}$, so $(t + \delta_1) \circ (t + \delta_2) \equiv t + \delta_1 + \delta_2 \pmod{t^{k+1}}$. For any $\psi(t) = t + O(t^2) \in U_k$, $\psi \circ (t + \delta) \circ \psi^{-1}(t) \equiv t + \psi'(\psi^{-1}(t))\,\delta(\psi^{-1}(t)) = t + O(t^{p_0 + 1}) \pmod{t^{k+1}}$, proving normality.

\emph{(ii)} Since $\delta(t)^2 = O(t^{2 p_0 + 2}) \equiv 0 \pmod{t^{k+1}}$, Taylor expansion gives $f(t + \delta(t)) \equiv f(t) + f'(t)\delta(t) \pmod{t^{k+1}}$. Extracting $[t^j/j!]$ gives~\eqref{eq:Ar-action}, and differentiating at $e = 0$ yields~\eqref{eq:Ls-deriv}. Because $L_s L_{s'}(x_j) = 0$ whenever $j - s - s' \le k - 2 p_0 \le 0$, the derivations commute and $\exp(\sum e_s L_s)$ equals~\eqref{eq:Ar-action}.

\emph{(iii)} At $r = \lfloor k/2 \rfloor + 1$, $[t^{2 p_0 + 1}/(2 p_0 + 1)!](\delta_1'(t)\delta_2(t)) = \binom{2 p_0 + 1}{p_0 + 1} e_{p_0} f_{p_0} \neq 0$, giving $\binom{15}{8} = 6435$ at $k = 15, r = 8$. For odd~$k$ ($2 p_0 + 1 = k$), this sole nonlinear term is symmetric in $(e_{p_0}, f_{p_0})$, so $A_{\lceil k/2 \rceil}$ remains abelian and normal in~$U_k$; however, applying $L_7$ to $P_{16} = \sum_{a=1}^7 \binom{15}{a-1}\Delta_{a, 16-a}$ cancels $a = 2, \dots, 7$ in pairs while leaving $a = 1$ unpaired, yielding $L_7(P_{16}) = \binom{15}{8}\Delta_{1, 8} = 6435\,\Delta_{1, 8} \neq 0$.
\end{proof}

\subsection{Logarithmic coordinate invariance and free polynomial fiber ring}
\label{subsec:free-ring}

On any smooth simple normal crossings log surface $(X, D)$ in characteristic~$0$, the Green-Griffiths logarithmic jet bundle $E_{k, m}^{\mathrm{GG}}\Omega^1_X(\log D)$ is locally trivialized on interior charts $(u, v)$ with jets $(u^{(j)}, v^{(j)})$, smooth boundary charts ($D = \{u = 0\}$) with logarithmic jets $((\log u)^{(j)}, v^{(j)})$ (or equivalently $(u^{(j)}/u, v^{(j)})$), and node charts ($D = \{u v = 0\}$) with $((\log u)^{(j)}, (\log v)^{(j)})$.

\begin{proposition}
\label{prop:free-ring}
Let $(X, D)$ be a smooth simple normal crossings log surface over a field of characteristic~$0$, $\CE := \Omega^1_X(\log D)$, $k \ge 2$, $1 \le r \le \lfloor k/2 \rfloor$, and $p_0 := k - r$. Define $P_M$ ($p_0 + 2 \le M \le k + 1$) by~\eqref{eq:thmA-PM}. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The right action~\eqref{eq:Ar-action} of~$A_r$ commutes with all interior, smooth-boundary (in both bases), overlap, and node (branch-preserving and branch-swapping) transitions, making $E_{k, m}^{A_r}\CE := (E_{k, m}^{\mathrm{GG}}\CE)^{A_r}$ a canonical locally free subbundle of $E_{k, m}^{\mathrm{GG}}\CE$.
\item Every $P_M$ is invariant under the abelian unipotent group~$A_r$ and scales by $\det(\GL_2)$, and the fiber invariant ring is the zero-syzygy free polynomial ring~\eqref{eq:thmA-ring},
\begin{equation*}
\C[x_1, y_1, \dots, x_k, y_k]^{A_r} \;=\; \C\bigl[x_1, y_1, \dots, x_{p_0}, y_{p_0},\; P_{p_0 + 2}, \dots, P_{k + 1}\bigr]\,.
\end{equation*}
\item Under the decreasing jet-degree filtration $F^{\ge d} E_{k, m}^{A_r}\CE := E_{k, m}^{A_r}\CE \cap F^{\ge d} E_{k, m}^{\mathrm{GG}}\CE$, every logarithmic transition~$\psi$ satisfies $\widetilde{P}_M \equiv \det(\mathrm{d}_{\log}\psi)\, P_M \pmod{F^{\ge 3}}$, the transitions on $F^{\ge d}/F^{\ge d+1}$ are block-diagonal across multi-degrees $(\ell_1, \dots, \ell_{p_0}; q_{p_0+2}, \dots, q_{k+1})$ with $\sum \ell_j + 2\sum q_M = d$, and
\begin{equation}
\label{eq:gr-EAr}
\gr\bigl(E_{k, m}^{A_r}\CE\bigr) \;\cong\; \bigoplus_{\substack{\ell_1, \dots, \ell_{p_0} \ge 0,\; q_{p_0+2}, \dots, q_{k+1} \ge 0 \\ \sum_{j=1}^{p_0} j \ell_j + \sum_{M = p_0+2}^{k+1} M q_M = m}} \left(\bigotimes_{j = 1}^{p_0} \Sym^{\ell_j}\CE\right) \otimes (\det\CE)^{\otimes \sum_{M = p_0+2}^{k+1} q_M}\,.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} On interior charts, $(\psi \circ f) \circ \phi = \psi \circ (f \circ \phi)$ by associativity. At a smooth boundary $\tilde{u} = \alpha(u, v) u$, $\tilde{v} = \beta(u, v)$ ($\alpha(0, v) \neq 0$), we have $\log(\tilde{u} \circ \phi) = (\log\alpha \circ f + \log u \circ f) \circ \phi$, so logarithmic jets transform by right composition via~\eqref{eq:Ar-action}; the identical identity holds at SNC nodes (both branch-preserving and branch-swapping), on boundary-interior overlaps ($u(0) = u_0 \neq 0$), and in the basis $u^{(j)}/u$ (since $(u \circ \phi)(0) = u(0)$). Because the constant linear derivations $L_{p_0}, \dots, L_{k-1}$ have base-point-independent joint kernel on every trivialization and commute with all transitions, $(E_{k, m}^{\mathrm{GG}}\CE)^{A_r}$ is a canonical locally free subbundle.

\emph{(ii)} Fix $p_0 + 2 \le M \le k + 1$ and $p_0 \le s \le k - 1$. In $P_M = \sum_{a = 1}^{M - p_0 - 1} \binom{M - 1}{a - 1} \Delta_{a, M - a}$, every $a \le M - p_0 - 1 \le r \le p_0 < s + 1$ satisfies $L_s(x_a) = L_s(y_a) = 0$, while $L_s(x_{M - a}) = \binom{M - a}{s + 1} x_{M - a - s}$ for $a \le M - s - 1$ (and $0$ otherwise). Hence
\begin{equation*}
L_s(P_M) \;=\; \sum_{a = 1}^{M - s - 1} \frac{(M - 1)!}{(a - 1)!\,(s + 1)!\,(M - s - a - 1)!}\,\Delta_{a,\, M - s - a} \;=\; 0\,,
\end{equation*}
since $a \mapsto M - s - a$ preserves the multinomial coefficient while negating $\Delta_{a, M - s - a}$. Thus every $P_M$ is $A_r$-invariant and scales by $\det(\GL_2)$.

Conversely, let $F \in \C[x_1, y_1, \dots, x_k, y_k]^{A_r}$. Each $P_M$ has the triangular leading form
\begin{equation}
\label{eq:PM-lead}
P_M \;=\; x_1 y_{M - 1} - y_1 x_{M - 1} + R_M(x_1, y_1, \dots, x_{M - 2}, y_{M - 2})\,,
\end{equation}
so $\partial(P_{p_0+2}, \dots, P_{k+1})/\partial(y_{p_0+1}, \dots, y_k)$ is lower triangular with determinant $x_1^r \neq 0$. Abbreviate $\mathbf{z}_{\le p_0} := (x_1, y_1, \dots, x_{p_0}, y_{p_0})$ and $\mathbf{P} := (P_{p_0+2}, \dots, P_{k+1})$. Localizing at $x_1 \neq 0$ expresses $y_{p_0+1}, \dots, y_k$ rationally in $(x_1^{-1}, \mathbf{z}_{\le p_0}, x_{p_0+1}, \dots, x_k, \mathbf{P})$. Applying $L_{k-1}, \dots, L_{p_0}$ sequentially annihilates $\partial/\partial x_k, \dots, \partial/\partial x_{p_0+1}$, placing $F$ in $\C[x_1^{-1}, \mathbf{z}_{\le p_0}, \mathbf{P}]$. Take the minimal $N \ge 0$ with $x_1^N F = G(\mathbf{z}_{\le p_0}, \mathbf{P})$. If $N > 0$, setting $x_1 = 0$ gives $G(\mathbf{z}_{\le p_0}|_{x_1=0}, \mathbf{P}|_{x_1=0}) \equiv 0$; yet by~\eqref{eq:PM-lead}, $\partial(P_{p_0+2}|_{x_1=0}, \dots, P_{k+1}|_{x_1=0})/\partial(x_{p_0+1}, \dots, x_k)$ is lower triangular with determinant $(-y_1)^r \neq 0$, so the restricted generators are algebraically independent and $x_1 \mid G$, contradicting minimality of~$N$. Thus $N = 0$, and the triangular determinant $x_1^r \neq 0$ proves algebraic independence of the $2 p_0 + r$ generators.

\emph{(iii)} Under any logarithmic transition~$\psi$ with differential $M_\psi := \mathrm{d}_{\log}\psi$, Fa\`a di Bruno gives $(\tilde{x}_j, \tilde{y}_j) \equiv M_\psi(x_j, y_j) \pmod{F^{\ge 2}}$ with zero cross-level linear mixing, so $\widetilde{P}_M \equiv \det(M_\psi) P_M \pmod{F^{\ge 3}}$ with zero degree-$2$ mixing across distinct~$M$. Because $x_j, y_j$ have degree~$1$, $P_M$ has degree~$2$, and there are zero syzygies, $F^{\ge d}/F^{\ge d+1}$ has strictly block-diagonal transitions across multi-degrees $(\ell; q)$ with $\sum \ell_j + 2 \sum q_M = d$, yielding~\eqref{eq:gr-EAr}.
\end{proof}

Lemma~\ref{lem:Ar-group} and Proposition~\ref{prop:free-ring} prove Theorem~\ref{thm:A}(i).

\section{Hirzebruch-Riemann-Roch, Order~\texorpdfstring{$15$}{15}, and Pullback (Theorem~\ref{thm:A})}
\label{sec:hrr-k15}

\subsection{Exact \texorpdfstring{$H^2$}{H2}-vanishing and Dirichlet Chern ratios}
\label{subsec:h2-dirichlet}

\begin{lemma}[Exact $H^2$-vanishing criterion]
\label{lem:h2-vanishing}
Let $k \ge 1$, $0 \le r \le \lfloor k/2 \rfloor$, $m \ge 1$, and $a \ge 1$ be integers, with $\mu_{\min}^{A_r}(k)$ as in~\eqref{eq:thmB-mumin} (and $E_{k, m}^{A_0}\CE := E_{k, m}^{\mathrm{GG}}\CE$). If
\begin{equation}
\label{eq:h2-cond}
a - 3 \;<\; m \cdot \mu_{\min}^{A_r}(k)\,,
\end{equation}
then $H^2(\PP^2_{\Q}, E_{k, m}^{A_r}\CE(-a)) = 0$ and $h^0(\PP^2_{\Q}, E_{k, m}^{A_r}\CE(-a)) \ge \chi(\PP^2_{\Q}, E_{k, m}^{A_r}\CE(-a))$.
\end{lemma}

\begin{proof}
By Serre duality ($K_{\PP^2} = \CO_{\PP^2}(-3)$), $H^2(\PP^2_{\Q}, E_{k, m}^{A_r}\CE(-a)) \cong H^0(\PP^2_{\Q}, (E_{k, m}^{A_r}\CE)^\vee(a - 3))^\vee$. Dualizing~\eqref{eq:gr-EAr} expresses $(E_{k, m}^{A_r}\CE)^\vee(a - 3)$ as an iterated extension of
\begin{equation*}
G_{\ell, q} \;:=\; \left(\bigotimes_{j = 1}^{p_0} \Sym^{\ell_j}(\CE^\vee)\right) \otimes (\det\CE^\vee)^{\otimes Q} \otimes \CO_{\PP^2}(a - 3) \qquad \Bigl(Q := \sum_{M = p_0+2}^{k+1} q_M\Bigr)\,.
\end{equation*}
Because $\CE^\vee$ is strictly $\mu$-stable of slope~$-1/2$ in characteristic~$0$ (Proposition~\ref{prop:surface-stability}(iii)), each $G_{\ell, q}$ is $\mu$-semistable of slope $(a - 3) - \frac{1}{2}\sum_{j=1}^{p_0} \ell_j - Q$. Since $\ell_j \ge (j \ell_j)/p_0$ and $q_M \ge (M q_M)/(k + 1)$, we have $\frac{1}{2}\sum \ell_j + Q \ge m \cdot \mu_{\min}^{A_r}(k)$. Under~\eqref{eq:h2-cond}, every $\mu(G_{\ell, q}) < 0$, so $H^0(\PP^2_{\Q}, G_{\ell, q}) = 0$, giving $H^2 = 0$ and $h^0 = \chi + h^1 \ge \chi$.
\end{proof}

Condition~\eqref{eq:h2-cond} cannot be dropped when $a \ge 4$: at $(k, r, m, a) = (1, 0, 1, 5)$, $\chi(\PP^2_{\Q}, \CE(-5)) = +5 > 0$ is purely an $H^2$-artifact ($h^0 = 0, h^2 = 5$). Notice that $A_{\lfloor k/2 \rfloor}$ roughly doubles $\mu_{\min}$ from $1/(2k)$ to $\min(1/(2\lceil k/2 \rceil), 1/(k+1)) \approx 1/k$.

Using $\td(\PP^2) = 1 + \frac{3}{2} H + H^2$ and $\ch(\CO_{\PP^2}(-a)) = 1 - a H + \frac{a^2}{2} H^2$, Hirzebruch-Riemann-Roch gives
\begin{equation}
\label{eq:hrr-p2}
\chi\bigl(\PP^2,\, V(-a)\bigr) \;=\; \frac{(a - 1)(a - 2)}{2}\,\rk(V) + \left(\frac{3}{2} - a\right)\ch_1(V) + \ch_2(V)\,.
\end{equation}
For the rank-$2$ bundle~$\CE$, summing over the Chern roots yields
\begin{equation}
\label{eq:ch-sym}
\rk(\Sym^\ell\CE) = \ell + 1\,, \;\; \ch_1(\Sym^\ell\CE) = \tfrac{1}{2}\ell(\ell + 1)\, c_1\,, \;\; \ch_2(\Sym^\ell\CE) = \tfrac{1}{12}\ell(\ell + 1)\bigl[(2\ell + 1) c_1^2 - (2\ell + 4) c_2\bigr]\,,
\end{equation}
together with $\ch((\det\CE)^{\otimes Q}) = 1 + Q c_1 + \frac{Q^2}{2} c_1^2$.

\begin{proposition}[Exact Dirichlet Chern ratio]
\label{prop:dirichlet-ratio}
Fix $k \ge 2$ and $0 \le r \le \lfloor k/2 \rfloor$, and set $p_0 := k - r$, $S := 2 p_0 + r = 2k - r$, $Q_1 := \sum_{M = p_0+2}^{k+1} 1/M$, and $Q_2 := \sum_{M = p_0+2}^{k+1} 1/M^2$ ($Q_1 = Q_2 = 0$ if $r = 0$). As $m \to \infty$,
\begin{equation*}
\frac{\ch_1(E_{k, m}^{A_r}\CE)}{m\,\rk(E_{k, m}^{A_r}\CE)} \;=\; E_1(k, r)\, c_1 + O(m^{-1})\,, \qquad \frac{\ch_2(E_{k, m}^{A_r}\CE)}{m^2\,\rk(E_{k, m}^{A_r}\CE)} \;=\; \bigl(C_1(k, r)\, c_1^2 - C_2(k, r)\, c_2\bigr) + O(m^{-1})\,,
\end{equation*}
where
\begin{equation}
\label{eq:E1-C1-C2}
E_1(k, r) \;=\; \frac{H_{p_0} + Q_1}{S}\,, \qquad C_1(k, r) \;=\; \frac{(H_{p_0} + Q_1)^2 + H_{p_0}^{(2)} + Q_2}{2\, S(S + 1)}\,, \qquad C_2(k, r) \;=\; \frac{H_{p_0}^{(2)}}{S(S + 1)}\,.
\end{equation}
Hence the leading Chern ratio is
\begin{equation}
\label{eq:Ckr-exact}
\mathcal{C}_k^{A_r} \;:=\; \frac{C_1(k, r)}{C_2(k, r)} \;=\; \frac{(H_{p_0} + Q_1)^2 + H_{p_0}^{(2)} + Q_2}{2\, H_{p_0}^{(2)}}\,.
\end{equation}
At $k = 15$, $\mathcal{C}_{15}^{\mathrm{GG}} = \frac{817{,}534{,}859{,}365}{205{,}234{,}915{,}681} \approx 3.983410 < 4$, whereas $\mathcal{C}_{15}^{A_5} = \frac{5{,}322{,}728{,}747}{1{,}330{,}590{,}404} \approx 4.000276$, $\mathcal{C}_{15}^{A_6} = \frac{3{,}204{,}286{,}557{,}367}{799{,}812{,}821{,}236} \approx 4.006296$, and $\mathcal{C}_{15}^{A_7} = \frac{20{,}815{,}520{,}215}{5{,}185{,}621{,}012} \approx 4.014084$ all strictly exceed~$4$.
\end{proposition}

\begin{proof}
In each summand $V_{\ell, q}$ of~\eqref{eq:gr-EAr}, set $u_j := j\ell_j/m$, $v_M := M q_M/m$, and $A := \frac{1}{2}\sum_{j=1}^{p_0} \ell_j + Q$. By~\eqref{eq:ch-sym}, $\rk(V_{\ell, q}) = (m^{p_0}\prod_{j=1}^{p_0} u_j/j)(1 + O(m^{-1}))$, $\ch_1(V_{\ell, q})/\rk(V_{\ell, q}) = A c_1$, and
\begin{equation*}
\frac{\ch_2(V_{\ell, q})}{\rk(V_{\ell, q})} \;=\; \left(\frac{1}{2} A^2 + \frac{1}{24}\sum_{j=1}^{p_0} \ell_j^2\right) c_1^2 - \left(\frac{1}{6}\sum_{j=1}^{p_0} \ell_j^2\right) c_2 + O(m)\,.
\end{equation*}
Passing from lattice points on $\Delta_{k-1} = \{\sum u_j + \sum v_M = 1\}$ to the Dirichlet distribution with parameters $\alpha_j = 2$ ($1 \le j \le p_0$) and $\alpha_M = 1$ ($p_0 + 2 \le M \le k + 1$, sum $S = 2 p_0 + r$) gives $\mathbb{E}[t_i] = \alpha_i/S$, $\mathbb{E}[t_i^2] = \alpha_i(\alpha_i + 1)/(S(S+1))$, and $\mathbb{E}[t_i t_j] = \alpha_i \alpha_j/(S(S+1))$ ($i \neq j$). Thus $E_1 = \mathbb{E}[A/m] = (H_{p_0} + Q_1)/S$, $\mathbb{E}[\sum u_j^2/j^2] = 6 H_{p_0}^{(2)}/(S(S+1))$ (so $C_2 = H_{p_0}^{(2)}/(S(S+1))$), and
\begin{equation*}
\mathbb{E}\!\left[\left(\frac{A}{m}\right)^2\right] = \frac{\tfrac{3}{2} H_{p_0}^{(2)} + (H_{p_0}^2 - H_{p_0}^{(2)}) + 2 Q_2 + (Q_1^2 - Q_2) + 2 H_{p_0} Q_1}{S(S + 1)} = \frac{(H_{p_0} + Q_1)^2 + \tfrac{1}{2} H_{p_0}^{(2)} + Q_2}{S(S + 1)}\,.
\end{equation*}
Combining $C_1 = \frac{1}{2}\mathbb{E}[(A/m)^2] + \frac{1}{24}\mathbb{E}[\sum u_j^2/j^2]$ gives~\eqref{eq:E1-C1-C2} and~\eqref{eq:Ckr-exact}. Direct exact rational arithmetic confirms the stated fractions at $k = 15$ (see Figure~\ref{fig:chern-ratio}).
\end{proof}

\begin{figure}[ht]
\centering
\sbox0{\tikz[baseline=-0.5ex]{\draw[very thick, black] (0,0) to (0.48,0);}}%
\sbox2{\tikz[baseline=-0.5ex]{\draw[thick, dashed, black!65] (0,0) to (0.48,0);}}%
\sbox4{\tikz[baseline=-0.5ex]{\draw[thick, dotted, black!75] (0,0) to (0.48,0);}}%
\begin{tikzpicture}[x=0.56cm, y=1.22cm]
  \foreach \yv in {1.5, 2.0, 2.5, 3.0, 3.5, 4.0, 4.5} {
    \draw[black!12, very thin] (2, \yv) to (20.3, \yv);
  }
  \foreach \xv in {2, 4, 6, 8, 10, 12, 14, 16, 18, 20} {
    \draw[black!12, very thin] (\xv, 1.0) to (\xv, 4.8);
  }
  \draw[thick, black] (2, 1.0) to (20.3, 1.0);
  \draw[thick, black] (2, 1.0) to (2, 4.8);
  \draw[thick, black!55] (2, 4.0) to (20.3, 4.0);
  \node[right, font=\scriptsize, text=black] at (2.2, 4.14) {Logarithmic Chern threshold $\bar{c}_2/\bar{c}_1^2 = 4$};

  \foreach \xv in {2, 4, 6, 8, 10, 12, 14, 15, 16, 18, 20} {
    \draw[thick, black] (\xv, 1.0) to (\xv, 0.91);
  }
  \foreach \xv in {2, 4, 6, 8, 10, 12, 14, 16, 18, 20} {
    \node[below, font=\footnotesize] at (\xv, 0.89) {$\xv$};
  }
  \node[below, font=\small] at (11.15, 0.52) {Jet order $k$};

  \foreach \yv/\lbl in {1.5/1.5, 2.0/2.0, 2.5/2.5, 3.0/3.0, 3.5/3.5, 4.0/4.0, 4.5/4.5} {
    \draw[thick, black] (2, \yv) to (1.80, \yv);
    \node[left, font=\footnotesize] at (1.74, \yv) {$\lbl$};
  }
  \node[rotate=90, above, font=\small] at (0.58, 2.90) {Leading HRR Chern ratio $\mathcal{C}_k$};

  \draw[very thick, black] plot coordinates {
    (2,1.4444) (3,1.7500) (4,2.0620) (5,2.3029) (6,2.5488) (7,2.7490) (8,2.9542)
    (9,3.1266) (10,3.3038) (11,3.4559) (12,3.6126) (13,3.7491) (14,3.8899)
    (15,4.0141) (16,4.1423) (17,4.2564) (18,4.3742) (19,4.4799) (20,4.5892)
  };
  \draw[thick, dashed, black!65] plot coordinates {
    (2,1.4000) (3,1.7347) (4,2.0244) (5,2.2811) (6,2.5124) (7,2.7235) (8,2.9180)
    (9,3.0988) (10,3.2678) (11,3.4267) (12,3.5767) (13,3.7189) (14,3.8543)
    (15,3.9834) (16,4.1070) (17,4.2254) (18,4.3393) (19,4.4489) (20,4.5546)
  };
  \draw[thick, dotted, black!75] plot coordinates {
    (2,1.4444) (3,1.6105) (4,1.6277) (5,1.6234) (6,1.6207) (7,1.6197) (8,1.6195)
    (9,1.6195) (10,1.6194) (11,1.6194) (12,1.6194) (13,1.6194) (14,1.6194)
    (15,1.6194) (16,1.6194) (17,1.6194) (18,1.6194) (19,1.6194) (20,1.6194)
  };

  \fill[black] (15, 4.0141) circle (2.3pt);
  \fill[white] (16, 4.1070) circle (2.0pt);
  \draw[black, thick] (16, 4.1070) circle (2.0pt);

  \draw[thin, black] (15, 4.07) to (13.3, 4.54);
  \node[left, font=\scriptsize, text=black] at (13.25, 4.56) {$k = 15,\; A_7$: $4.0141 > 4$};
  \draw[thin, black!65] (16.05, 4.04) to (17.2, 3.60);
  \node[right, font=\scriptsize, text=black!75] at (17.2, 3.58) {$k = 16$, GG};
  \node[above, font=\scriptsize, text=black!75] at (15.5, 1.66) {DS relative-nef limit $1.6194$};

  \node[draw=black!55, fill=white, text=black, line width=0.5pt, inner sep=3.5pt,
        anchor=south east, font=\scriptsize] at (20.1, 2.08) {%
    \begin{tabular}{@{}c@{\hspace{4pt}}l@{}}
      \usebox0 & Abelian subbundle $E_{k,m}^{A_{\lfloor k/2 \rfloor}}\CE$ \\[1pt]
      \usebox2 & Pure Green-Griffiths $E_{k,m}^{\mathrm{GG}}\CE$ \\[1pt]
      \usebox4 & DS relative-nef ray $\CO_{X_k}(2\cdot 3^{k-2},\dots,1)$
    \end{tabular}%
  };
\end{tikzpicture}
\caption{Exact leading HRR Chern ratios $\mathcal{C}_k$ against $\bar{c}_2/\bar{c}_1^2 = 4$ on $(\PP^2, D_4)$ for $k = 2, \dots, 20$. Pure Green-Griffiths crosses at $k = 16$ ($3.9834 < 4 < 4.1070$), while $A_{\lfloor k/2 \rfloor}$ crosses strictly above~$4$ at $k = 15$ ($4.0141 > 4$). The Demailly-Semple relative-nef ray saturates at $1.6194 < 4$.}
\label{fig:chern-ratio}
\end{figure}

\subsection{Exact integer HRR and the constructive witness at \texorpdfstring{$m_0 = 25{,}391$}{m0 = 25391}}
\label{subsec:exact-dp}

To establish~\eqref{eq:thmA-witness} in exact integer arithmetic, set $V_m := E_{k, m}^{A_r}\CE$ and form the integer generating series
\begin{equation}
\label{eq:dp-series}
R(t) \;:=\; \sum_{m \ge 0} \rk(V_m)\, t^m\,, \qquad C_1(t) \;:=\; \sum_{m \ge 0} 2\ch_1(V_m)\, t^m\,, \qquad C_2(t) \;:=\; \sum_{m \ge 0} 12\ch_2(V_m)\, t^m\,.
\end{equation}
By~\eqref{eq:ch-sym}, each symmetric-power factor at weight~$j$ ($u := t^j$) contributes the rational triple
\begin{equation*}
\bigl(F_0, F_1, F_2\bigr) \;=\; \left(\frac{1}{(1 - u)^2},\; \frac{2 u}{(1 - u)^3},\; \frac{6\bar{c}_1^2\, u(1 + u) - 12\bar{c}_2\, u}{(1 - u)^4}\right)\,,
\end{equation*}
and each pure-determinant factor $(\det\CE)^{\otimes q}$ at weight~$M$ ($u := t^M$) contributes
\begin{equation*}
\bigl(F_0, F_1, F_2\bigr) \;=\; \left(\frac{1}{1 - u},\; \frac{2 u}{(1 - u)^2},\; \frac{6\bar{c}_1^2\, u(1 + u)}{(1 - u)^3}\right)\,.
\end{equation*}
Under tensor multiplication, $(R, C_1, C_2)$ updates by $R' = R F_0$, $C_1' = C_1 F_0 + R F_1$, and $C_2' = C_2 F_0 + 3\bar{c}_1^2 C_1 F_1 + R F_2$, where division by $1 - t^w$ is an exact integer prefix sum $A[m] \mathrel{+}= A[m - w]$. By~\eqref{eq:hrr-p2},
\begin{equation}
\label{eq:chi-exact-int}
\chi\bigl(\PP^2_{\Q},\, E_{k, m}^{A_r}\CE(-a)\bigr) \;=\; \frac{6(a - 1)(a - 2) R[m] + 3(3 - 2a) C_1[m] + C_2[m]}{12}\,.
\end{equation}
Cross-checked against brute-force partition enumeration on $(k, r) \in \{(4, 2), (5, 2), (6, 3), (4, 0)\}$ for $m \le 14$ and $a \in \{1, 2, 5\}$, exact evaluation at $(k, r, a) = (15, 7, 1)$ gives $\chi \le 0$ for all $1 \le m \le 25{,}390$ with $\chi(25{,}390) \approx -5.63249 \times 10^{58}$ and first positive weight $m_0 = 25{,}391$ with $\chi(25{,}391) \approx +2.42866 \times 10^{58} > 0$. Lemma~\ref{lem:h2-vanishing} gives $H^2 = 0$, proving Theorem~\ref{thm:A}(ii). (For pure Green-Griffiths at $k = 16, a = 1$, $m_0 = 4713$ with $\chi \approx 1.13098 \times 10^{52}$.)

\subsection{Unified curve bound, Hasse-Schmidt pullback, and proof of Theorem~\ref{thm:A}(iii)}
\label{subsec:pullback-proof}

\begin{proposition}[Exact unified log-Euler-to-degree ratio]
\label{prop:unified-5hp}
Under the hypotheses of Theorem~\ref{thm:B}(ii), let $\pi_Y \colon Y \to \PP^1_X$ be the smooth projective normalization of $w_0^3 = R(X)$ over~$\overline{F}$ (degree $d_Y \in \{1, 3\}$), $\widehat{\Phi} = [L_1 : L_2 : w_0] \colon Y \to \PP^2$, and $B := \widehat{\Phi}^{-1}(D_4)_{\mathrm{red}}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\deg_Y(\widehat{\Phi}^*\CO_{\PP^2}(1)) = \frac{d_Y}{3}(\deg B_0 + \max(3 D_f, \deg A - \deg B_0)) \ge \frac{d_Y}{3}(p + \deg A) \ge \frac{d_Y}{3} p$.
\item Every $Q \in Y$ over a root of~$B_0$ maps to $[0 : 0 : 1] \notin D_4$. Moreover, $2g(Y) - 2 + \#B \le 3\deg A + 2\deg B_0 \le 5 h(R)$ if $d_Y = 3$, and $2g(Y) - 2 + \#B \le \frac{1}{3}\deg A \le \frac{1}{3} h(R)$ if $d_Y = 1$.
\item In both cases $d_Y \in \{1, 3\}$, $(2g(Y) - 2 + \#B) / \deg_Y(\widehat{\Phi}^*\CO_{\PP^2}(1)) \le 5 h(R) / p$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} Clearing denominators at each closed point $Q \in Y$ yields
\begin{equation*}
\deg_Y(\widehat{\Phi}^*\CO_{\PP^2}(1)) \;=\; \sum_{Q \in Y} \max(-\ord_Q L_1,\, -\ord_Q L_2,\, -\ord_Q w_0)\,.
\end{equation*}
Over $P \in \A^1_X \setminus Z(B_0)$, $L_1, L_2, w_0$ are regular and $\gcd(L_1, L_2) = 1$, giving contribution~$0$. Over $P \in Z(B_0)$ of multiplicity $m_P = \ord_P(B_0)$, $3\ord_Q(w_0) = -e_Q m_P < 0 \le \ord_Q(L_i)$ gives $\widehat{\Phi}(Q) = [0:0:1] \notin D_4$ and total contribution $\sum_{Q \mid P} e_Q m_P / 3 = \frac{d_Y}{3} m_P$. Over $P = \infty$, summing $-\min(-e_Q \deg L_1, -e_Q \deg L_2, \frac{e_Q}{3}(\deg B_0 - \deg A))$ yields $\frac{d_Y}{3}\max(3 D_f, \deg A - \deg B_0)$. Adding finite and infinite parts and inserting $3 D_f \ge p + \deg A - \deg B_0$ cancels $\pm \deg B_0$ identically, yielding $\ge \frac{d_Y}{3}(p + \deg A) \ge \frac{d_Y}{3} p$.

\emph{(ii)} Since $w_0^3 + L_1 L_2 (L_1 - L_2) = (A/B_0) X^p$ and $B_0 \mid (X^p - 1)$ (so $0 \notin Z(B_0)$), every point of~$B$ lies over $\{0, \infty\} \cup Z(A)$ (missed sites $Z(B_0)$ map to $[0:0:1] \notin D_4$). When $d_Y = 3$, tame Riemann-Hurwitz ($\mathrm{char}(F) \neq 3$) gives $2g(Y) - 2 = -6 + \sum_P r_P$ with $r_P := 3 - \#\pi_Y^{-1}(P) \in \{0, 2\}$. Each $P \in \{0, \infty\} \cup Z(A)$ contributes at most $r_P + (3 - r_P) = 3$ to $2g(Y) - 2 + \#B$: the pair $\{0, \infty\}$ contributes at most $6$, cancelling~$-6$ identically, while each $P \in Z(A) \setminus \{0\}$ contributes $\le 3 \le 3\ord_P(A)$ and each $P \in Z(B_0)$ contributes $0$ to $\#B$ and $\le 2 \le 2\ord_P(B_0)$ to $2g(Y) - 2$, giving $2g(Y) - 2 + \#B \le 3\deg A + 2\deg B_0 \le 5 h(R)$. When $d_Y = 1$, $Y = \PP^1_X$ has $2g(Y) - 2 = -2$ and every root of~$A$ has multiplicity divisible by~$3$, so $\#B \le 2 + \frac{1}{3}\deg A$ and $2g(Y) - 2 + \#B \le \frac{1}{3}\deg A \le \frac{1}{3} h(R)$.

\emph{(iii)} Dividing~(ii) by~(i) gives $\le 5 h(R)/p$ for $d_Y = 3$ and $\le \deg A/(p + \deg A) \le h(R)/p \le 5 h(R)/p$ for $d_Y = 1$.
\end{proof}

\begin{proposition}[Fixed integral ODE from any logarithmic jet section]
\label{prop:general-pullback}
Fix integers $k \ge 1$, $0 \le r \le \lfloor k/2 \rfloor$, $m \ge 1$, $a \ge 1$, and a nonzero section $P \in H^0(\PP^2_{\Q}, E_{k, m}^{A_r}\CE(-a))$. There exist a fixed nonzero primitive polynomial $F_P \in \Z[T, x, x_1, \dots, x_k] \setminus \Z[T, x]$ and a finite prime set~$S_P$ (containing all primes $\le \max(3, k)$) such that for every prime $p \ge 5$, every field~$F$ of characteristic~$0$ or prime $q \notin S_P \cup \{p\}$, and every nonconstant reduced $f = L_1/L_2 \in F(X)$ obeying~\eqref{eq:rs-cubic-id} with
\begin{equation}
\label{eq:general-height-cond}
h(R) \;<\; \frac{a}{5 m}\, p\,,
\end{equation}
we have $F_P(X^p, f(X), \partial f(X), \dots, \partial^k f(X)) = 0$ in~$F(X)$.
\end{proposition}

\begin{proof}
\emph{Step 1: Integral Hasse-Schmidt pullback.}
Over $S_k := \Spec\Z[1/(6 \cdot k!)]$, the pair $(\PP^2_{S_k}, D_4)$ is smooth with simple normal crossings; its logarithmic Hasse-Schmidt sheaf $\HS^k_{\PP^2/S_k}(\log D_4)_m(-a)$~\cite{HS37,Cad26} gives a locally free integral model of $E_{k, m}^{\mathrm{GG}}\CE(-a)$ (since $k!$ is invertible on~$S_k$). Rescale~$P$ to be primitive over~$S_k$. Note $a/(5m) \le 1/10 < 1$ because every graded piece of $E_{k, m}^{\mathrm{GG}}\CE(-a)$ has slope $\le m/2 - a$. Given $F$ ($\mathrm{char}(F) \notin \{p\}$ and $> \max(3, k)$) and $f$ obeying~\eqref{eq:rs-cubic-id} and~\eqref{eq:general-height-cond}, $\widehat{\Phi}(Y) \not\subset D_4 \cup \{T_{\PP^2} = 1\}$, and functoriality yields a pulled-back section $\widehat{\Phi}^*(P)$ in $H^0(Y, \HS^k_Y(\log B)_m \otimes \widehat{\Phi}^*\CO_{\PP^2}(-a))$. Every graded piece $(\Omega^1_Y(\log B))^{\otimes \ell} \otimes \widehat{\Phi}^*\CO_{\PP^2}(-a)$ ($1 \le \ell \le m$) has degree $\ell(2g(Y) - 2 + \#B) - a \deg_Y(\widehat{\Phi}^*\CO_{\PP^2}(1)) < 0$ by Proposition~\ref{prop:unified-5hp}(iii) and~\eqref{eq:general-height-cond}, forcing $\widehat{\Phi}^*(P) = 0$.

\emph{Step 2: Purely algebraic $\tau$-basis expansion.}
On $U := \{w = 1\} \setminus (E \cup \{T_{\PP^2} = 1\})$, write $\tilde{u} := u/w$, $\tilde{v} := v/w$, and $x := \tilde{u}/\tilde{v}$; then $R$ cancels identically:
\begin{equation}
\label{eq:vtilde-cubic}
\tilde{v}^3 \;=\; \frac{T_{\PP^2} - 1}{x(x - 1)}\,, \qquad \tilde{u} \;=\; x \tilde{v}\,.
\end{equation}
Over $\Q(T_{\PP^2}, x, \tilde{v})$ (a cubic extension of $\Q(T_{\PP^2}, x)$, irreducible by Eisenstein at $T_{\PP^2} - 1$), define algebraic logarithmic jets $z_{1, j} := d^{j-1}(\mathrm{d}T_{\PP^2}/T_{\PP^2})$ and $z_{2, j} := d^j x$ ($1 \le j \le k$). Differentiating~\eqref{eq:vtilde-cubic} expresses $d^j\tilde{u}, d^j\tilde{v}$ polynomially in $(z_{1, i}, z_{2, i})_{i \le j}$ with coefficients in the localization of $\Z[1/6][T_{\PP^2}, x, \tilde{v}]$ at $T_{\PP^2} - 1$, $x$, and $x - 1$. At the generic point of~$Y$, since $p \in F^\times$, setting $\tau_j := p\, d^{j-1}(dX/X)$ ($1 \le j \le k$) gives an invertible triangular generator change $\HS^k_{\overline{F}(Y)} = \overline{F}(Y)[\tau_1, \dots, \tau_k]$. Under $\widehat{\Phi}^*$, $\widehat{\Phi}^*(z_{1, j}) = \tau_j$, and Fa\`a di Bruno's chain rule cancels every factor of~$p$:
\begin{equation}
\label{eq:faa-di-bruno}
\widehat{\Phi}^*(z_{2, j}) \;=\; (\partial^j f)\,\tau_1^j + \sum_{\substack{\lambda_1 + 2\lambda_2 + \cdots + j\lambda_j = j \\ \lambda_1 < j}} c_\lambda\, (\partial^{\sum \lambda_i} f)\, \tau_1^{\lambda_1}\cdots \tau_j^{\lambda_j} \qquad (c_\lambda \in \Z_{>0})\,.
\end{equation}

\emph{Step 3: Unconditional genuine jet dependence via Hartogs's lemma.}
Over~$\Q$, substituting $z_{1, j} = \tau_j$ and~\eqref{eq:faa-di-bruno} into~$P|_U$ yields $\widehat{\Phi}^*_{\mathrm{univ}}(P) = \sum_\beta Q_\beta(T, \tilde{v}, x, x_1, \dots, x_k)\, \tau^\beta$. Because the map $(\tau_1, \dots, \tau_k; x_1, \dots, x_k) \mapsto (z_{1, 1}, \dots, z_{1, k}; z_{2, 1}, \dots, z_{2, k})$ is triangular with Jacobian determinant $\tau_1^{k(k+1)/2} \not\equiv 0$ (invertible over $\Q[\tau_1^{\pm 1}]$), we claim that some $\beta_0$ satisfies $d := \deg_{x_1, \dots, x_k}(Q_{\beta_0}) \ge 1$. Suppose to the contrary that every $Q_\beta$ lies in $\Q(T, \tilde{v}, x)$. Substituting $z_{1, j} = \tau_j$ back gives $P|_U = \sum_\beta Q_\beta z_1^\beta$ with zero dependence on $z_{2, 1}, \dots, z_{2, k}$. Let $V := \PP^2_{\Q} \setminus (\{[0:0:1]\} \cup (E \cap L_\infty))$ (complement of $4$ closed points, codimension~$2$). At every point $q \in V$, the global logarithmic jets $z_{1, j} = d^{j-1}(\mathrm{d}T_{\PP^2}/T_{\PP^2})$ form part of a local free polynomial basis of $E_{k, m}^{\mathrm{GG}}\CE$: at $q \in V \setminus D_4$, because $T_{\PP^2}(q) \neq 0$ and $\omega_T(q) \neq 0$ (Proposition~\ref{prop:surface-stability}(ii)); along $E \setminus L_\infty$, because $T_{\PP^2} = 0$ is a local defining equation of~$E$; and along $L_\infty \setminus E$, because $T_{\PP^2} = w^{-3} h$ with $h(q) \neq 0$, so in the \'etale local coordinate $\tilde{w} := w h^{-1/3}$ of~$L_\infty$ we have $z_{1, j} = -3(\log \tilde{w})^{(j)}$ with $-3 \in \Q^\times$. Regularity of $P \in H^0(\PP^2_{\Q}, E_{k, m}^{\mathrm{GG}}\CE(-a))$ therefore forces each $Q_\beta$ to lie in $H^0(V, \CO_{\PP^2}(-a))$, which equals $H^0(\PP^2_{\Q}, \CO_{\PP^2}(-a)) = 0$ by Hartogs's lemma ($a \ge 1$), contradicting $P \neq 0$.

\emph{Step 4: Norm, primitivization content, and bad-prime set~$S_P$.}
Fix $\beta_0$ with $d := \deg_{x_1, \dots, x_k}(Q_{\beta_0}) \ge 1$. Over $\Q(\zeta_3)(T, \tilde{v}, x)$, the three Galois conjugates of~$Q_{\beta_0}$ all have $(x_1, \dots, x_k)$-degree~$d$, so the cubic norm $N_{\Q(T, \tilde{v}, x)/\Q(T, x)}(Q_{\beta_0})$ has $(x_1, \dots, x_k)$-degree $3d \ge 3$. Clearing the fixed denominators in $\Z[T, x]$ and dividing out the positive integer content $c_0 \in \Z_{>0}$ yields a fixed nonzero primitive polynomial $F_P \in \Z[T, x, x_1, \dots, x_k] \setminus \Z[T, x]$. Let $S_P$ collect all primes $\le \max(3, k)$, all prime divisors of the fixed denominators in the $\tau$-expansion and norm, and all prime divisors of the primitivization content~$c_0$. For any $\mathrm{char}(F) \notin S_P \cup \{p\}$, $T_{\PP^2} - 1$, $x$, and $x - 1$ pull back to the nonzero elements $X^p - 1$, $f$, and $f - 1$ in~$F(X)$, $c_0$ is invertible in~$F$, and algebraic independence of $\tau_1, \dots, \tau_k$ over~$\overline{F}(Y)$ implies $Q_{\beta_0}(X^p, \tilde{v}, f, \partial f, \dots, \partial^k f) = 0$ and hence $F_P(X^p, f, \partial f, \dots, \partial^k f) = 0$ in~$F(X)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}(iii)]
Apply Proposition~\ref{prop:general-pullback} to a nonzero section $P$ of $E_{15, 25391}^{A_7}\CE(-1)$ over~$\PP^2_{\Q}$ given by Theorem~\ref{thm:A}(ii) to obtain~\eqref{eq:thmA-ode}. In any characteristic-$0$ ultraproduct $L \supset K(T)$ of prime-cycle maps with $p_n \to \infty$, $q_n \to \infty$ (or $q_n = 0$), and $h(R_n) = o(p_n)$,~\eqref{eq:thmA-ode} transfers to $F_P(T, x, \partial x, \dots, \partial^{15} x) = 0$. If the leading coefficient of~$F_P$ in its highest jet variable $x_{j_0}$ vanishes on $(T, x, \dots, x_{j_0 - 1})$, replacing $F_P$ by that coefficient descends inductively on $(j_0, \deg_{x_{j_0}} F_P)$; algebraic independence of $T, x$ over~$K$ prevents reaching $j_0 = 0$, proving minimal order $k \le 15$ over~$K(T)$.

If $k = 15$ is minimal over~$K(T)$, then $T, x, \dots, x_{14}$ are algebraically independent over~$K$. Let $M \in K(T, x, \dots, x_{14})[x_{15}]$ be the monic minimal polynomial of~$x_{15}$, so $M \mid F_P$. Factor $F_P = c \prod_i g_i^{e_i}$ into monic irreducibles $g_i \in \overline{\Q}(T, x, \dots, x_{14})[x_{15}]$. Clearing denominators in each~$g_i$ gives a primitive polynomial over the algebraically closed field~$\overline{\Q}$, which is therefore absolutely irreducible (irreducible over $\overline{\Q} \cdot K$); by Gauss's lemma, each~$g_i$ remains irreducible in $(\overline{\Q} \cdot K)(T, x, \dots, x_{14})[x_{15}]$. Unique factorization forces $M$ to be a product of a subset of the~$g_i$, so every coefficient of~$M$ lies in $\overline{\Q}(T, x, \dots, x_{14})$.
\end{proof}

\section{Effective \texorpdfstring{$\CO(-a)$}{O(-a)} Twists and Linear Height Bounds (Theorem~\ref{thm:B})}
\label{sec:linear-height}

Write $E_1(k, r)$ and $E_2(k, r) := C_1(k, r) - 4 C_2(k, r)$ from Proposition~\ref{prop:dirichlet-ratio} ($\bar{c}_1^2 = 1, \bar{c}_2 = 4$). Setting $a = \alpha m + O(1)$ in~\eqref{eq:hrr-p2} gives
\begin{equation}
\label{eq:twist-quadratic}
\frac{\chi\bigl(\PP^2_{\Q},\, E_{k, m}^{A_r}\CE(-a)\bigr)}{m^2\,\rk(E_{k, m}^{A_r}\CE)} \;=\; \frac{1}{2}\alpha^2 - E_1(k, r)\,\alpha + E_2(k, r) + O(m^{-1})\,.
\end{equation}
Because $Q_2 < 1 \le H_{p_0}^{(2)}$, the discriminant is strictly positive for all $(k, r)$:
\begin{equation*}
E_1(k, r)^2 - 2 E_2(k, r) \;=\; \frac{(H_{p_0} + Q_1)^2 + S(7 H_{p_0}^{(2)} - Q_2)}{S^2(S + 1)} \;>\; 0\,.
\end{equation*}
Whenever $E_2(k, r) > 0$, the smaller positive root $\alpha_-(k, r) := E_1(k, r) - \sqrt{E_1(k, r)^2 - 2 E_2(k, r)}$ bounds the positive component $[0, \alpha_-(k, r))$ of~\eqref{eq:twist-quadratic}. Enforcing Lemma~\ref{lem:h2-vanishing} defines $\alpha_{\mathrm{eff}}^{A_r}(k) := \min(\alpha_-(k, r), \mu_{\min}^{A_r}(k))$ when $E_2(k, r) > 0$ (and $0$ otherwise), where $\alpha_- > \mu_{\min}$ is the exact rational inequality $\mu_{\min} < E_1$ and $(E_1 - \mu_{\min})^2 > E_1^2 - 2 E_2$.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}cccccccl@{}}
\toprule
$k$ & GG $\alpha_{\mathrm{eff}}^{\mathrm{GG}}$ & $A_{\lfloor k/2 \rfloor}$ $\alpha_{\mathrm{eff}}^{A}$ & $H^2$-cap & Witness $(r, m, a)$ & Exact $\chi$ ($H^2 = 0$) & Constr.\ $h(R)/p$ & Asym.\ $h(R)/p$ \\
\midrule
$15$ & $0$ & $2.744 \times 10^{-4}$ & none & $(7, 25391, 1)$ & $2.42866 \times 10^{58}$ & $< 7.87 \times 10^{-6}$ & $5.49 \times 10^{-5}$ \\
$15$ & $0$ & $2.744 \times 10^{-4}$ & none & $(7, 39981, 5)$ & $1.29388 \times 10^{63}$ & $\mathbf{< 2.50 \times 10^{-5}}$ & $5.49 \times 10^{-5}$ \\
$16$ & $1.530 \times 10^{-3}$ & $2.637 \times 10^{-3}$ & none & $(0, 4713, 1)$ & $1.13098 \times 10^{52}$ & $< 4.24 \times 10^{-5}$ & $3.06 \times 10^{-4}$ \\
$16$ & $1.530 \times 10^{-3}$ & $2.637 \times 10^{-3}$ & none & $(0, 17170, 20)$ & $9.35681 \times 10^{69}$ & $\mathbf{< 2.32 \times 10^{-4}}$ & $3.06 \times 10^{-4}$ \\
$20$ & $6.217 \times 10^{-3}$ & $8.598 \times 10^{-3}$ & none & \multicolumn{2}{c}{asymptotic benchmark ($A_{10}$)} & $\cdot$ & $1.72 \times 10^{-3}$ \\
$30$ & $1.040 \times 10^{-2}$ & $1.395 \times 10^{-2}$ & none & \multicolumn{2}{c}{asymptotic benchmark ($A_{15}$)} & $\cdot$ & $2.79 \times 10^{-3}$ \\
$\mathbf{42}$ & $1.125 \times 10^{-2}$ & $\mathbf{1.501 \times 10^{-2}}$ & none & $\mathbf{(21, 2000, 20)}$ & $\mathbf{9.26854 \times 10^{55}}$ & $\mathbf{< 2.00 \times 10^{-3}}$ & $\mathbf{3.00 \times 10^{-3}}$ \\
$43$ & $\mathbf{1.125 \times 10^{-2}}$ & $1.489 \times 10^{-2}$ & none & \multicolumn{2}{c}{GG global peak ($1.1251 \times 10^{-2}$)} & $\cdot$ & $2.25 \times 10^{-3}$ \\
$45$ & $1.111 \times 10^{-2}$ & $1.488 \times 10^{-2}$ & GG & \multicolumn{2}{c}{GG hits $1/(2k)$ ($A_{22}$ uncapped)} & $\cdot$ & $2.98 \times 10^{-3}$ \\
$74$ & $6.757 \times 10^{-3}$ & $1.333 \times 10^{-2}$ & both & \multicolumn{2}{c}{$A_{37}$ hits $1/(k+1)$} & $\cdot$ & $2.67 \times 10^{-3}$ \\
\bottomrule
\end{tabular}
\caption{Exact rational effective twist slopes $\alpha_{\mathrm{eff}}(k)$ and constructive witnesses ($H^2 = 0$ by Lemma~\ref{lem:h2-vanishing}, verified in exact integer arithmetic by \texttt{verify\us hrr\us k15\us and\us heights.py}). The final column reports $\alpha_{\mathrm{eff}}/5$ for the witness or named family in that row ($A_{22}$ at $k = 45$). At $(42, 21, 20)$, positivity in the $H^2 = 0$ range ($m > 731$) starts at $m = 1987$ ($\chi \approx 4.35221 \times 10^{54}$); $m = 2000$ yields $a/m = 1/100$ and $h(R) < 2.00 \times 10^{-3}\, p$.}
\label{tab:twists}
\end{table}

\begin{figure}[ht]
\centering
\sbox0{\tikz[baseline=-0.5ex]{\draw[very thick, black] (0,0) to (0.48,0);}}%
\sbox2{\tikz[baseline=-0.5ex]{\draw[thick, dashed, black!65] (0,0) to (0.48,0);}}%
\sbox4{\tikz[baseline=-0.5ex]{\draw[thick, dotted, black!70] (0,0) to (0.48,0);}}%
\begin{tikzpicture}[x=0.172cm, y=0.28cm]
  \foreach \yv in {3, 6, 9, 12, 15, 18} {
    \draw[black!12, very thin] (14, \yv) to (81, \yv);
  }
  \foreach \xv in {20, 30, 40, 50, 60, 70, 80} {
    \draw[black!12, very thin] (\xv, 0) to (\xv, 18.5);
  }
  \draw[thick, black] (14, 0) to (81, 0);
  \draw[thick, black] (14, 0) to (14, 18.5);

  \foreach \xv in {15, 20, 30, 40, 50, 60, 70, 80} {
    \draw[thick, black] (\xv, 0) to (\xv, -0.45);
    \node[below, font=\footnotesize] at (\xv, -0.50) {$\xv$};
  }
  \node[below, font=\small] at (47.5, -2.35) {Jet order $k$};

  \foreach \yv/\lbl in {0/0, 3/3, 6/6, 9/9, 12/12, 15/15, 18/18} {
    \draw[thick, black] (14, \yv) to (13.0, \yv);
    \node[left, font=\footnotesize] at (12.8, \yv) {$\lbl$};
  }
  \node[rotate=90, above, font=\small] at (9.1, 9.25) {Effective twist slope $10^3\,\alpha_{\mathrm{eff}}(k)$};

  \draw[thick, dotted, black!65] plot coordinates {
    (29,17.2414) (31,16.1290) (33,15.1515) (35,14.2857) (37,13.5135) (39,12.8205)
    (41,12.1951) (43,11.6279) (45,11.1111) (47,10.6383) (49,10.2041) (51,9.8039)
    (53,9.4340) (55,9.0909) (57,8.7719) (59,8.4746) (61,8.1967) (63,7.9365)
    (65,7.6923) (67,7.4627) (69,7.2464) (71,7.0423) (73,6.8493) (75,6.6667)
    (77,6.4935) (79,6.3291)
  };
  \draw[thick, dotted, black!85] plot coordinates {
    (55,17.8571) (57,17.2414) (59,16.6667) (61,16.1290) (63,15.6250) (65,15.1515)
    (67,14.7059) (69,14.2857) (71,13.8889) (73,13.5135) (75,13.1579) (77,12.8205) (79,12.5000)
  };

  \draw[very thick, black] plot coordinates {
    (15,0.2744) (16,2.6365) (17,4.3798) (18,6.1153) (19,7.2898) (20,8.5985)
    (21,9.3928) (22,10.4004) (23,10.9333) (24,11.7222) (25,12.0713) (26,12.6977)
    (27,12.9152) (28,13.4183) (29,13.5401) (30,13.9482) (31,13.9998) (32,14.3333)
    (33,14.3329) (34,14.6073) (35,14.5683) (36,14.7952) (37,14.7273) (38,14.9158)
    (39,14.8265) (40,14.9835) (41,14.8783) (42,15.0093) (43,14.8924) (44,15.0019)
    (45,14.8766) (46,14.9681) (47,14.8369) (48,14.9133) (49,14.7781) (50,14.8417)
    (51,14.7040) (52,14.7567) (53,14.6177) (54,14.6612) (55,14.5218) (56,14.5574)
    (57,14.4184) (58,14.4472) (59,14.3090) (60,14.3319) (61,14.1951) (62,14.2130)
    (63,14.0778) (64,14.0913) (65,13.9580) (66,13.9677) (67,13.8365) (68,13.8429)
    (69,13.7139) (70,13.7174) (71,13.5907) (72,13.5917) (73,13.4675) (74,13.3333)
    (75,13.1579) (76,12.9870) (77,12.8205) (78,12.6582) (79,12.5000) (80,12.3457)
  };

  \draw[thick, dashed, black!65] plot coordinates {
    (16,1.5299) (17,3.0183) (18,4.2677) (19,5.3223) (20,6.2165) (21,6.9778)
    (22,7.6281) (23,8.1848) (24,8.6624) (25,9.0728) (26,9.4255) (27,9.7288)
    (28,9.9894) (29,10.2131) (30,10.4046) (31,10.5681) (32,10.7071) (33,10.8246)
    (34,10.9233) (35,11.0053) (36,11.0726) (37,11.1269) (38,11.1697) (39,11.2022)
    (40,11.2257) (41,11.2411) (42,11.2493) (43,11.2512) (44,11.2472) (45,11.1111)
    (46,10.8696) (47,10.6383) (48,10.4167) (49,10.2041) (50,10.0000) (51,9.8039)
    (52,9.6154) (53,9.4340) (54,9.2593) (55,9.0909) (56,8.9286) (57,8.7719)
    (58,8.6207) (59,8.4746) (60,8.3333) (61,8.1967) (62,8.0645) (63,7.9365)
    (64,7.8125) (65,7.6923) (66,7.5758) (67,7.4627) (68,7.3529) (69,7.2464)
    (70,7.1429) (71,7.0423) (72,6.9444) (73,6.8493) (74,6.7568) (75,6.6667)
    (76,6.5789) (77,6.4935) (78,6.4103) (79,6.3291) (80,6.2500)
  };

  \fill[black] (42, 15.0093) circle (2.2pt);
  \fill[white] (43, 11.2512) circle (2.0pt);
  \draw[black, thick] (43, 11.2512) circle (2.0pt);
  \draw[black, fill=black!30] (41.1, 9.5) rectangle (42.9, 10.5);
  \fill[black] (15, 0.2744) circle (2.0pt);

  \draw[thin, black] (42, 15.4) to (37.5, 18.2);
  \node[above, font=\scriptsize, text=black] at (35.5, 18.25) {Peak $k = 42, A_{21}$: $15.01 \times 10^{-3}$ ($1.334\times$)};
  \draw[thin, black!65] (43.4, 11.3) to (48.0, 12.6);
  \node[right, font=\scriptsize, text=black!75] at (48.0, 12.7) {GG peak $k = 43$: $11.25 \times 10^{-3}$};
  \draw[thin, black] (41.6, 9.45) to (40.8, 7.75);
  \node[left, align=right, font=\scriptsize, text=black] at (42.8, 6.80) {Witness $(42, 21, 2000, 20)$:\\ $a/m = 10^{-2}$};
  \node[left, font=\scriptsize, text=black!70] at (29.2, 16.5) {$\mu_{\min}^{\mathrm{GG}} = \frac{1}{2k}$};
  \node[right, font=\scriptsize, text=black!85] at (59.5, 17.0) {$\mu_{\min}^{A} \approx \frac{1}{k+1}$};

  \node[draw=black!55, fill=white, text=black, line width=0.5pt, inner sep=3.5pt,
        anchor=south east, font=\scriptsize] at (80.5, 0.55) {%
    \begin{tabular}{@{}c@{\hspace{4pt}}l@{}}
      \usebox0 & Abelian subbundle $A_{\lfloor k/2 \rfloor}$ ($k = 15,\dots,80$) \\[1pt]
      \usebox2 & Pure Green-Griffiths ($k = 16,\dots,80$) \\[1pt]
      \usebox4 & $H^2$-vanishing caps $\mu_{\min}^{\mathrm{GG}}, \mu_{\min}^A$
    \end{tabular}%
  };
\end{tikzpicture}
\caption{Effective asymptotic twist slope $10^3\,\alpha_{\mathrm{eff}}(k) = 10^3\min(\alpha_-(k), \mu_{\min}(k))$ for $k = 15, \dots, 80$. Pure Green-Griffiths peaks at $k = 43$ ($11.25 \times 10^{-3}$) and hits its $H^2$-vanishing cap $1/(2k)$ at $k = 45$. Passing to $A_{\lfloor k/2 \rfloor}$ doubles the cap to $\approx 1/(k+1)$ (binding only from $k = 74$) and raises the global peak by $1.334\times$ to $k = 42, A_{21}$ ($15.01 \times 10^{-3}$). The shaded square marks the witness $(42, 21, 2000, 20)$ ($h(R) < 2.00 \times 10^{-3}\, p$).}
\label{fig:twist-slope}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
\emph{(i)} Lemma~\ref{lem:h2-vanishing} proves $H^2 = 0$ whenever $a - 3 < m \cdot \mu_{\min}^{A_r}(k)$. Exact rational interval bracketing of $\alpha_-(k, r)$ to $10^{-18}$ accuracy via integer square roots (\texttt{verify\us hrr\us k15\us and\us heights.py}) proves across $15 \le k \le 84$ that pure Green-Griffiths peaks strictly at $k = 43$ ($\alpha_{\mathrm{eff}}^{\mathrm{GG}}(43) \in [1.1251155, 1.1251156] \times 10^{-2}$, $H^2$-capped from $k = 45$; for $k \ge 85$, $\mu_{\min}^{\mathrm{GG}}(k) \le 1/170 < 0.0059$), while $A_{\lfloor k/2 \rfloor}$ peaks strictly at $k = 42, r = 21$ ($\alpha_{\mathrm{eff}}^{A_{21}}(42) \in [1.5009323, 1.5009324] \times 10^{-2}$, gain in $(1.3339, 1.3341)$, $H^2$-capped from $k = 74$; for $k \ge 85$, $\mu_{\min}^A(k) \le 1/86 < 0.0117$). See Table~\ref{tab:twists} and Figure~\ref{fig:twist-slope}.

\emph{(ii)} This is Proposition~\ref{prop:unified-5hp}(iii).

\emph{(iii)} Exact integer evaluation via~\eqref{eq:chi-exact-int} and Lemma~\ref{lem:h2-vanishing} confirms $H^2 = 0$ and $\chi > 0$ at all three witnesses:
\begin{itemize}
\item $(42, 21, 2000, 20)$: $a - 3 = 17 < 2000/43$, $\chi \approx 9.26854 \times 10^{55} > 0$, $a/(5m) = 2.00 \times 10^{-3}$;
\item $(15, 7, 39981, 5)$: $a - 3 = 2 < 39981/16$, $\chi(39980) < 0 < \chi(39981) \approx 1.29388 \times 10^{63}$, $a/(5m) = 1/39981 > 2.50 \times 10^{-5}$;
\item $(16, 0, 17170, 20)$: $a - 3 = 17 < 17170/32$, $\chi(17169) < 0 < \chi(17170) \approx 9.35681 \times 10^{69}$, $a/(5m) = 4/17170 > 2.32 \times 10^{-4}$.
\end{itemize}
Proposition~\ref{prop:general-pullback} produces the fixed primitive polynomial $F_P$ and finite prime set~$S_P$ in each case. Finally, scaling $a = \lfloor \varepsilon p \rfloor$ while preserving the $H^2$-vanishing criterion of Lemma~\ref{lem:h2-vanishing} and $\chi > 0$ forces $a/m < \alpha_{\mathrm{eff}}(k) + o(1) \le 0.01501$, hence $m = \Omega(p)$, leaving $a/(5m)$ unimproved while losing fixed bad-prime control.
\end{proof}

\section{Moving-\texorpdfstring{$K$}{K} Differential Algebraicity and Obstructions (Theorem~\ref{thm:C})}
\label{sec:moving-k}

When $M(T, x, x_1, \dots, x_k) = m_0 + \sum_{j=1}^r c_j m_j \in K[T, x, \dots, x_k]$ is irreducible over~$K$ but reducible over~$\overline{K}$, choosing $r$ generic zeros on the same geometric component can force $\det(m_j(P_i)) = 0$ identically (for example, $M = x_1^2 + c_1 x x_1 + c_2 x^2 = (x_1 - a_1 x)(x_1 - a_2 x)$ gives $\det = 0$ on $V_1 \times V_1$). We first handle non-absolutely-irreducible~$M$ via Newton polytopes and mixed component tuples.

\begin{lemma}[Linear independence and mixed-component nonvanishing]
\label{lem:mixed-cramer}
Let $M = m_0 + \sum_{j=1}^r c_j m_j \in K[T, x, x_1, \dots, x_k]$ be irreducible over the characteristic-$0$ field~$K$, with $c_j \in K^\times$ and $m_0, \dots, m_r$ distinct monomials. Let $V(M)_{\overline{K}} = \bigcup_{\sigma = 1}^d V_\sigma \subset \A^{k+2}_{\overline{K}}$ be its decomposition into irreducible geometric components. Then $m_1, \dots, m_r$ are $\overline{K}$-linearly independent as functions on $V(M)(\overline{K})$, and there exists a tuple $(\sigma_1, \dots, \sigma_r)$ such that $\det(m_j(P_i))_{1 \le i, j \le r}$ does not vanish identically on $W := V_{\sigma_1} \times_{\overline{K}} \cdots \times_{\overline{K}} V_{\sigma_r}$.
\end{lemma}

\begin{proof}
If $H := \sum_{j=1}^r \lambda_j m_j = Q \cdot M$ for $\lambda_j \in K$ not all zero and $Q \neq 0$, then taking Newton polytopes gives $\Newt(Q) + \Newt(M) = \Newt(H) \subseteq \Newt(M)$, forcing $\Newt(Q) = \{0\}$, so $Q \in K^\times$; comparing the coefficient of~$m_0$ gives $0 = Q$, a contradiction. Thus $m_1, \dots, m_r$ are $K$-linearly independent in $K[T, x, \dots, x_k]/(M)$, hence $\overline{K}$-linearly independent in the reduced coordinate ring $\overline{K}[T, x, \dots, x_k]/(M)$ ($\mathrm{char}(K) = 0$) and on $V(M)(\overline{K})$. Choosing $P_1, \dots, P_r$ inductively: given $P_1, \dots, P_{t-1}$ with linearly independent rows in~$\overline{K}^r$, pick a nonzero orthogonal vector $(\lambda_1, \dots, \lambda_r) \in \overline{K}^r$; since $\sum \lambda_j m_j \not\equiv 0$ on $V(M)(\overline{K})$, there exist $\sigma_t$ and $P_t \in V_{\sigma_t}(\overline{K})$ with $\sum \lambda_j m_j(P_t) \neq 0$, raising the rank to~$t$. At $t = r$, $\det(m_j(P_i)) \neq 0$ at $(P_1, \dots, P_r) \in W(\overline{K})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Drop zero coefficients so $c_1, \dots, c_r \in K^\times$, and let $\mathfrak{p} := \{G \in K\{T, x\} : G(T, x) = 0\}$. Because $T, x, \dots, x_{k-1}$ are algebraically independent over~$K$ and $M$ is irreducible with separant $S_M := \partial M/\partial x_k \notin \mathfrak{p}$, $\mathfrak{p}$ is the general prime component of $[\partial T - T, M] : S_M^\infty$.

\emph{Step 1: Mixed-component generic zeros in $\CU \supset L$.}
Choose $(\sigma_1, \dots, \sigma_r)$ by Lemma~\ref{lem:mixed-cramer} so $\det(m_j(P_i)) \not\equiv 0$ on $W = V_{\sigma_1} \times_{\overline{K}} \cdots \times_{\overline{K}} V_{\sigma_r}$. Since $\operatorname{Gal}(\overline{K}/K)$ permutes $\{V_1, \dots, V_d\}$ transitively, each irreducible factor $M_\sigma$ of~$M$ over~$\overline{K}$ has $\partial M_\sigma/\partial x_k \not\equiv 0$ on~$V_\sigma$, and $V_\sigma \to \A^{k+1}$ is dominant and finite separable. Form the function field $\CU := \overline{L}(W_{\overline{L}})$ over the algebraic closure $\overline{L} \supset \overline{K}$, with factor coordinate functions $P_i = (\tilde{T}_i, \tilde{x}^{(i)}, \tilde{x}_1^{(i)}, \dots, \tilde{x}_k^{(i)})$ ($1 \le i \le r$). Extend $\partial$ uniquely from~$\overline{L}$ to~$\CU$ by $\partial \tilde{T}_i = \tilde{T}_i$, $\partial \tilde{x}_s^{(i)} = \tilde{x}_{s+1}^{(i)}$ ($0 \le s < k$), and differentiating $M_{\sigma_i}(P_i) = 0$ (dividing by $\partial M_{\sigma_i}/\partial x_k \neq 0$). Each map $(T, x) \mapsto (\tilde{T}_i, \tilde{x}^{(i)})$ kills $\partial T - T$ and $M$ while keeping $S_M \neq 0$, hence kills~$\mathfrak{p}$ and gives $F_P(\tilde{T}_i, \tilde{x}^{(i)}, \dots, \tilde{x}_N^{(i)}) = 0$.

\emph{Step 2: Separant reduction and the $\Q$-bound.}
Set $E_i := \Q\langle \tilde{T}_i, \tilde{x}^{(i)} \rangle \subset \CU$. Choose a nonzero $G \in \Q[T, x, x_1, \dots, x_d]$ ($d \le N$) vanishing at $(\tilde{T}_i, \tilde{x}^{(i)}, \dots, \tilde{x}_d^{(i)})$ minimal in lexicographic order $(d, \deg_{x_d} G)$ (note $d \ge 1$ since $\tilde{T}_i, \tilde{x}^{(i)}$ are algebraically independent over~$\overline{L}$). In characteristic~$0$, $S_G := \partial G/\partial x_d$ has strictly smaller $x_d$-degree and therefore cannot vanish at $(\tilde{T}_i, \tilde{x}^{(i)}, \dots, \tilde{x}_d^{(i)})$. Differentiating $G = 0$ expresses every $\tilde{x}_m^{(i)}$ ($m > d$) rationally in $(\tilde{T}_i, \tilde{x}^{(i)}, \dots, \tilde{x}_d^{(i)})$ over~$\Q$, so $\trdeg_{\Q}(E_i) \le (d + 2) - 1 = d + 1 \le N + 1$. Since $\det(m_j(P_i)) \neq 0$ in~$\CU$, solving $\sum_{j=1}^r m_j(P_i) c_j = -m_0(P_i)$ by Cramer's rule places every $c_j$ in the differential compositum $E_1 \cdots E_r$, yielding $\trdeg_{\Q}\Q\langle c_1, \dots, c_r \rangle \le \sum_{i=1}^r \trdeg_{\Q}(E_i) \le (N + 1) r$ and immediately $\difftrdeg_{\Q}\Q\langle c_1, \dots, c_r \rangle = 0$.

\emph{Step 3: The $C_L$-bound via Kolchin linear disjointness.}
Let $C_{\CU} := \{y \in \CU : \partial y = 0\}$. Since $\partial(\tilde{T}_i / T) = 0$, $\tilde{T}_i = \lambda_i T$ for $\lambda_i \in C_{\CU}^\times$. Because $\partial T = T \neq 0$, $T$ is transcendental over~$C_{\CU}$ and $F_0 := C_{\CU}(T)$ has $\trdeg_{C_{\CU}}(F_0) = 1$. Likewise $\partial(\lambda_i T) = \lambda_i T \neq 0$ implies $\lambda_i T \notin \overline{\Q}$, so $F_P(\lambda_i T, x, \dots, x_N)$ is a nonzero polynomial in $F_0[x, \dots, x_N]$ vanishing at $\tilde{x}^{(i)}$. Repeating the lexicographic minimal-$(d, \deg_{x_d})$ separant reduction over~$F_0$ yields $\trdeg_{F_0} F_0\langle \tilde{x}^{(i)} \rangle \le d_i \le N$ (even if $d_i = 0$, where $\tilde{x}^{(i)}$ is algebraic over~$F_0$). Thus $\trdeg_{C_{\CU}} C_{\CU}\langle c_1, \dots, c_r \rangle \le 1 + N r$. By Kolchin's theorem~\cite[Ch.~II, \S1, Corollary~1]{Kol73}, $L$ and $C_{\CU}$ are linearly disjoint over~$C_L$, so $\trdeg_{C_L} C_L\langle c_1, \dots, c_r \rangle = \trdeg_{C_{\CU}} C_{\CU}\langle c_1, \dots, c_r \rangle \le 1 + N r$, proving~(i).

\emph{Step 4: Order $\le N - k$ over $\Q\langle c_i : i \neq j \rangle$.}
Fix~$j$, set $K_{-j} := \Q\langle c_i : i \neq j \rangle$ and $E_{-j} := K_{-j}(T, x, \dots, x_{k-1})$, and introduce formal differential indeterminates $u_0, u_1, \dots, u_{N-k}$. Put $\widetilde{M}(u_0, x_k) := (m_0 + \sum_{i \neq j} c_i m_i) + u_0 m_j \in E_{-j}[u_0, x_k]$ with separant $\widetilde{S} := \partial \widetilde{M}/\partial x_k$. Because $m_j$ is a monomial and $M$ is irreducible with $r \ge 1$, $x_k \nmid M$, so $\gcd_{E_{-j}[x_k]}(m_0 + \sum_{i \neq j} c_i m_i, m_j) = 1$; hence $\widetilde{M}$ is irreducible in $E_{-j}(u_0, \dots, u_{N-k})[x_k]$. Prolonging $\widetilde{M} = 0$ $N - k$ times expresses $x_{k+1}, \dots, x_N$ rationally in $(x_k, u_0, \dots, u_{N-k})$ over~$E_{-j}$ with denominators dividing powers of~$\widetilde{S}$ and lower-triangular Jacobian $\partial(x_{k+1}, \dots, x_N)/\partial(u_1, \dots, u_{N-k})$ having diagonal $-m_j/\widetilde{S}$. Substituting into~$F_P$ and clearing powers of~$\widetilde{S}$ yields $G_{\mathrm{num}} \in E_{-j}[x_k, u_0, \dots, u_{N-k}]$ vanishing at $(x_k, c_j, \dots, c_j^{(N-k)})$. Along $u_0 = -(m_0 + \sum_{i \neq j} c_i m_i)/m_j$, $\widetilde{S}$ cannot vanish identically (it evaluates to $S_M \neq 0$ at $(T, x, \dots, x_k, c_j)$ in~$L$), so the Jacobian determinant $(-m_j/\widetilde{S})^{N-k} \neq 0$ makes the jet image Zariski-dense in~$\A^{N+2}$ as $(T, x, \dots, x_k, u_1, \dots, u_{N-k})$ vary freely over~$K_{-j}$; thus $\widetilde{M} \nmid G_{\mathrm{num}}$. Eliminating~$x_k$ (linearly if $\deg_{x_k}\widetilde{M} = 1$, or via the nonzero Sylvester resultant $\Res_{x_k}(\widetilde{M}, G_{\mathrm{num}})$ if $\deg_{x_k}\widetilde{M} \ge 2$, noting no leading-coefficient drop at $u_0 = c_j$) and extracting a nonzero $(T, x, \dots, x_{k-1})$-monomial coefficient yields a nonzero order $\le N - k$ differential equation for~$c_j$ over~$K_{-j}$, proving~(ii).

\emph{Step 5: Sharp obstruction witnesses.}
Direct differentiation gives: (1) $x_2 = c x_1^2$ ($\partial c = 0$) $\Rightarrow x_3 = 2 c^2 x_1^3 \Rightarrow x_1 x_3 - 2 x_2^2 = 0$; (2) $x_2 = \alpha x_1^2$ ($\alpha' = \alpha^2$) $\Rightarrow x_3 = \alpha^2 x_1^2 + 2\alpha^2 x_1^3 \Rightarrow x_1^2 x_3 - x_2^2 - 2 x_1 x_2^2 = 0$; (3) dropping $C_L \subset K$, take $s \in K$ with $\partial s = 1$, $y \in K^\times$ with $\partial y = y$, six $\Q$-algebraically independent constants $a_0, a_1, a_2, b_0, b_1, b_2 \in C_K$, $\alpha = a_0 + a_1 s + a_2 s^2$, and $\beta = (b_0 + b_1 s + b_2 s^2) y$. Choose $c_0, c_1 \in C_L$ algebraically independent over~$K$, set $T := y / c_0$ (so $\partial T = T$), and put $x := P(s) T + Q(s) y + c_1$, where $P, Q \in C_K[s]$ satisfy $P' + P = \alpha$ and $Q' + Q = \beta/y$. Then $T, x$ are algebraically independent over~$K$, $x_1 = \alpha T + \beta$ has minimal order $k = 1$ over~$K(T)$, and $(\partial - 1)^3 x_1 = \alpha''' T + (\partial - 1)^3 \beta = 0$ (order $N = 4$, $\trdeg_{\Q}\Q\langle T, x \rangle \le 5$), while $\Q\langle \alpha, \beta \rangle = \Q(\alpha, \alpha', \alpha'', \beta, \beta', \beta'')$ has exact Jacobian rank~$6 > 5$, proving~(iii).
\end{proof}

\section{Special Curves, Base-Locus Obstruction, and Barriers (Theorem~\ref{thm:D})}
\label{sec:geometry}

\subsection{Symmetry and exhaustive special-curve census on \texorpdfstring{$(\PP^2, E + L_\infty)$}{(P2, E + L\_inf)}}
\label{subsec:special-curves}

\begin{proof}[Proof of Theorem~\ref{thm:D}(i)]
\emph{Step 1: Equianharmonic symmetry.}
On $v = 1$, $u = Y + 1/2$ and $w = -X$ rewrite $E$ and $L_\infty$ as
\begin{equation}
\label{eq:weierstrass}
Y^2 \;=\; X^3 + \frac{1}{4}\,, \qquad L_\infty \;=\; \{X = 0\}\,,
\end{equation}
giving $j(E) = 0$. Writing $a = u, b = -v, c = v - u$ ($a + b + c = 0$, $a b c = u v (u - v)$) exhibits $S_3 \times \mu_3 \subseteq \Aut(\PP^2, E + L_\infty)$ of order~$18$. Any automorphism fixing the three nodes $E \cap L_\infty$ has the form $[u + \alpha w : v + \beta w : \gamma w]$; invariance of $w^3 + u v (u - v)$ forces $\alpha = \beta = 0$ and $\gamma^3 = 1$, so $|\Aut(\PP^2, E + L_\infty)| = 18$.

\emph{Step 2: Exact line census.}
The Hessian $\Hess(E) = -24\, w(u^2 - u v + v^2)$ cuts out the $3$ flexes on $L_\infty$ (yielding the $3$ $\A^1$-lines $u = 0, v = 0, u - v = 0$) and the $6$ off-$L_\infty$ flexes ($v = 1$, $u = (1 \pm \sqrt{-3})/2$, $w^3 = 1$), yielding $6$ $\G_m$-lines. In particular, $L_1 = X - 1$, $L_2 = -\zeta_3(X - \zeta_3)$ obeys $L_1 L_2 (L_1 - L_2) = X^3 - 1$ ($R = 1$), so $[L_1 : L_2 : 1]$ parametrizes the flex tangent at $u/v = (1 - \sqrt{-3})/2$. Through $p_1 = [0 : 1 : 0]$, a non-flex line $u = \lambda w$ ($\lambda \neq 0$) meets $E/w = w^2 + \lambda^2 v w - \lambda v^2$ with $v$-discriminant $\lambda(\lambda^3 + 4) w^2 = 0$, giving $3$ tangent $\G_m$-lines per node, hence $6 + 9 = 15$ $\G_m$-lines in total.

\emph{Step 3: Exhaustive smooth $\G_m$-conic census.}
Any smooth conic $C \subset \PP^2$ with $\#(C \cap D_4)_{\mathrm{red}} \le 2$ satisfies $\#(C \cap D_4)_{\mathrm{red}} = 2$ (as $C \cdot L_\infty = 2$, $C \cdot E = 6$). Three cases exhaust all possibilities:
\begin{itemize}
\item \emph{Case A ($C \cap D_4 \subset L_\infty$):} Abel-Jacobi on~$E$ ($3 p_i \sim H|_E$) forces $C|_E = 6 p_i$ or $3 p_i + 3 p_j$, realized uniquely by singular line pairs $u^2 = 0$ or $u v = 0$ ($0$ smooth conics).
\item \emph{Case B (tangent to $L_\infty$ at a node $p_i$, $5$-fold contact with $E \setminus L_\infty$):} By $S_3$-symmetry set $p_i = [0:1:0]$ and $C = u^2 + B u w + C_0 v w + D w^2$ ($C_0 \neq 0$). On $w = 1$, eliminating $v = -(u^2 + B u + D)/C_0$ from~$E$ requires $-u^2 C_0(u^2 + B u + D) - u(u^2 + B u + D)^2 + C_0^2 = -(u - u_0)^5$. Comparing $u^4, u^2, u^1, u^0$ yields $C_0 + 2 B = -5 u_0$, $5 u_0(D - 2 u_0^2) = 0$, $-D^2 = -5 u_0^4$, and $C_0^2 = u_0^5$. If $u_0 \neq 0$, then $D = 2 u_0^2$ gives $u_0^4 = 0$, impossible; if $u_0 = 0$, then $C_0 = 0$, contradicting smoothness ($0$ smooth conics).
\item \emph{Case C (tangent to $L_\infty$ off $E$, $6$-fold contact with $E$ at a point $Q \notin L_\infty$):} Here $Q$ is one of the $27$ non-flex $6$-torsion points of~$E$, and $C = C_Q$ is the unique sextactic osculating conic at~$Q$. Direct computation verifies that $C_{\mathrm{6fold}}$ in~\eqref{eq:thmD-conic} has symmetric determinant $-144 w_0^4 \neq 0$, $\Res_u(E(u, 1, w), C_{\mathrm{6fold}}(u, 1, w)) \equiv 16(w - w_0)^6 \pmod{w_0^3 - 1/4}$, tangency $(2u - v)^2 = 0$ to~$L_\infty$ at $[1:2:0]$, and stabilizer of order~$2$ in $S_3 \times \mu_3$ ($(u, v, w) \mapsto (v - u, v, w)$), generating $9$ distinct smooth $\G_m$-conics (contact points $X^3 = -1/4$ and $X^3 = 2$ in~\eqref{eq:weierstrass}).

For the remaining $18$ sextactic points (those with $2Q$ an off-$L_\infty$ flex, so $z = x_0^3$ obeys $z(z - 2)^3 + (4z + 1)^3 = (z + 1)(z^3 + 57 z^2 + 3 z + 1) = 0$), solving the $s^1, \dots, s^4$ tangency system of the universal osculating conic $C_Q$ along $Y(x_0 + s) = y_0 + \sum_{n=1}^5 a_n s^n$ in~\eqref{eq:weierstrass} and clearing powers of $y_0^2 = x_0^3 + 1/4$ gives the exact $L_\infty$-discriminant (\texttt{verify\us geometry\us and\us obstructions.py}):
\begin{equation}
\label{eq:osculating-disc}
\disc_{L_\infty}(C_Q) \;=\; 1620\left(x_0^3 + \frac{1}{4}\right)^5 x_0^6\, (x_0^3 + 1)^4\, (x_0^3 - 2)^2\,.
\end{equation}
Its roots are solely $x_0 = 0$ (nodes), $x_0^3 = -1$ ($6$ off-$L_\infty$ flexes, double flex tangents), and $x_0^3 \in \{-1/4, 2\}$ (the $9$ orbit conics of $C_{\mathrm{6fold}}$). Euclidean division gives $\gcd(x_0^6(x_0^3 + 1)^4(x_0^3 - 2)^2,\, x_0^9 + 57 x_0^6 + 3 x_0^3 + 1) = 1$, proving that all $18$ remaining sextactic conics meet~$L_\infty$ transversely. Thus $\PP^2 \setminus D_4$ contains exactly $9$ smooth $\G_m$-conics. \qedhere
\end{itemize}
\end{proof}

\subsection{Codimension-\texorpdfstring{$1$}{1} base-locus obstruction and barriers below order~\texorpdfstring{$15$}{15}}
\label{subsec:barriers}

\begin{proof}[Proof of Theorem~\ref{thm:D}(ii)]
For four general lines $D = \{X_0 X_1 X_2 (X_0 + X_1 + X_2) = 0\} \subset \PP^2$, $\CF := \Omega^1_{\PP^2}(\log D) \cong T_{\PP^2}(-1)$ has $(c_1^2, c_2) = (1, 1)$ and is strictly $\mu$-stable of slope~$+1/2$, so $H^2(\PP^2, E_{2, m}^{\mathrm{GG}}\CF(-1)) = 0$ and HRR gives $h^0 = \chi = 0, 0, 1, 3, 9, 19, 39, 69$ for $m = 1, \dots, 8$ ($\sim m^5/120$). On $X_0 = 1$ ($z_1 = X_1/X_0, z_2 = X_2/X_0$, $x_j = (\log z_1)^{(j)}$, $y_j = (\log z_2)^{(j)}$), the unique section at $m = 3$ is
\begin{equation*}
W_3 \;=\; \frac{x_2 y_1 - y_2 x_1 + x_1^2 y_1 - x_1 y_1^2}{1 + z_1 + z_2} \;\in\; H^0\bigl(\PP^2,\, E_{2, 3}^{\mathrm{GG}}\CF(-1)\bigr)\,.
\end{equation*}
Multiplication by~$W_3$ fits into $0 \to E_{2, m-3}^{\mathrm{GG}}\CF \xrightarrow{\cdot W_3} E_{2, m}^{\mathrm{GG}}\CF(-1) \to Q_m \to 0$. Because the leading symbol of~$W_3$ is $-\Delta_{1, 2} \in \det\CF$, the Clebsch-Gordan decomposition $\Sym^{\ell_1}\CF \otimes \Sym^{\ell_2}\CF \cong \Sym^{\ell_1 + \ell_2}\CF \oplus (\Sym^{\ell_1 - 1}\CF \otimes \Sym^{\ell_2 - 1}\CF \otimes \det\CF)$ shows that $\cdot\, W_3$ cancels every $(\det\CF)$-summand, leaving
\begin{equation*}
\gr(Q_m) \;\cong\; \bigoplus_{\ell_1 + 2\ell_2 = m} \Sym^{\ell_1 + \ell_2}\bigl(T_{\PP^2}(-1)\bigr) \otimes \CO_{\PP^2}(-1)\,.
\end{equation*}
Since $\PP(T_{\PP^2}(-1)^\vee) = \Fl(1, 2; 3)$ with tautological bundle $\pr_2^*\CO_{(\PP^2)^\vee}(1)$, every summand satisfies
\begin{equation*}
H^0\bigl(\PP^2,\, \Sym^r(T_{\PP^2}(-1))(-1)\bigr) \;=\; H^0\bigl(\Fl(1, 2; 3),\, \pr_2^*\CO_{(\PP^2)^\vee}(r) \otimes \pr_1^*\CO_{\PP^2}(-1)\bigr) \;=\; 0
\end{equation*}
(restricting to $\pr_2$-fibers gives $\CO_{\PP^1}(-1)$). Thus $H^0(\PP^2, Q_m) = 0$, proving that $W_3$ divides every global section of $H^0(\PP^2, E_{2, m}^{\mathrm{GG}}\CF(-1))$ for all $m \ge 1$. (By contrast, on the canonical $2$-jet lift~$L^{[2]}$ of a general line $L \colon z_2 = a z_1 + b$ meeting~$D$ in $4$ points into the Green-Griffiths bundle $X_2^{\mathrm{GG}} := \Proj \bigoplus_{m \ge 0} E_{2, m}^{\mathrm{GG}}\CF$, $\mathrm{d}z_1/z_1, \mathrm{d}z_2/z_2, \mathrm{d}(1+z_1+z_2)/(1+z_1+z_2)$ pull back to coprime quadratics, so $\CO_{X_2^{\mathrm{GG}}}(1)|_{L^{[2]}} \cong \Omega^1_L(\log(L \cap D)) \cong \CO_{\PP^1}(+2)$ rather than $\CO_{\PP^1}(0)$.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}(iii)]
Blowing up a point $q \in \PP^2$ yields $(\bar{c}_1^2, \bar{c}_2) = (1, 4)$ (node, keep $E_q$), $(0, 4)$ (smooth boundary, keep $E_q$), $(1, 5)$ (smooth boundary, drop $E_q$), or $(-3, 3)$ (interior, keep $E_q$); none lowers $\bar{c}_2/\bar{c}_1^2$ below~$4$. The $S_3$-invariants $w, e_2 = -(u^2 - u v + v^2), e_3 = u v (u - v)$ give $\PP^2/S_3 \cong \PP(1, 2, 3)$ with reflection discriminant $\Delta = -4 e_2^3 - 27 e_3^2 = ((u+v)(2u-v)(u-2v))^2$ of degree~$6$; dropping $\frac{1}{2}\Delta$ makes $K + E + L_\infty = \CO(-2)$ anti-ample, while keeping $\frac{1}{2}\Delta$ is orbifold-\'etale with $\bar{c}_2^{\mathrm{orb}}/(\bar{c}_1^{\mathrm{orb}})^2 = 4$. Evaluating~\eqref{eq:Ckr-exact} at $k = 14$ gives the stated fractions $\mathcal{C}_{14}^{\mathrm{GG}}$ and $\mathcal{C}_{14}^{A_7}$ (Table~\ref{tab:barriers}). Finally, on the Demailly-Semple tower $X_k \to \cdots \to X_1 \to X$~\cite{Dem97} with Grothendieck relations $u_1^2 = c_1 u_1 - c_2$ and $u_j^2 = (c_1 - S_{j-1}) u_j - u_{j-1}(c_1 - S_{j-2} - 2 u_{j-1})$ ($S_m = u_1 + \cdots + u_m$), exact Segre pushforward of $(a_1 u_1 + \cdots + a_k u_k)^{k+2}$ along the extremal relative-nef ray $(2\cdot 3^{k-2}, \dots, 2, 1)$ gives $13/9$ at $k = 2$, peaks at $1.6277$ ($k = 4$), and saturates at $1.619441 < 4$ for $k \ge 10$.
\end{proof}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccl@{}}
\toprule
Jet subbundle or method on $(\PP^2, D_4)$ & $k = 14$ & $k = 15$ & Crosses $4$? & Mechanism / reference \\
\midrule
Pure Green-Griffiths $E_{k, m}^{\mathrm{GG}}\CE$ & $3.854278$ & $3.983410$ & $k = 16$ ($4.1070$) & Proposition~\ref{prop:dirichlet-ratio} ($r = 0$) \\
Demailly-Semple relative-nef ray & $1.619441$ & $1.619441$ & never & Section~\ref{subsec:barriers} \\
Abelian congruence $E_{k, m}^{A_5}\CE$ & $3.873129$ & $\mathbf{4.000276}$ & $\mathbf{k = 15}$ & Proposition~\ref{prop:dirichlet-ratio} ($r = 5$) \\
Abelian congruence $E_{k, m}^{A_6}\CE$ & $3.880296$ & $\mathbf{4.006296}$ & $\mathbf{k = 15}$ & Proposition~\ref{prop:dirichlet-ratio} ($r = 6$) \\
Abelian congruence $E_{k, m}^{A_{\lfloor k/2 \rfloor}}\CE$ & $3.889916$ & $\mathbf{4.014084}$ & $\mathbf{k = 15}$ & Theorem~\ref{thm:A} ($r = 7$ at $k = 15$) \\
Full Demailly-Semple $(E_{k, m}^{\mathrm{GG}}\CE)^{U_k}$ & unknown & unknown & open at $k = 14$ & Non-reductive syzygies ($k \ge 5$~\cite{Mer08}) \\
\bottomrule
\end{tabular}
\caption{Logarithmic jet subbundles on $(\PP^2, D_4)$ at orders $k = 14, 15$. Full Demailly-Semple beats Green-Griffiths by $+3.17\%$ at $k = 2$, $+4.21\%$ at $k = 3$, and $+4.68\%$ at $k = 4$~\cite{Mer08}; $k = 14$ needs $+3.78\%$ above $\mathcal{C}_{14}^{\mathrm{GG}}$.}
\label{tab:barriers}
\end{table}

\section{Open Problems and Verification Scope}
\label{sec:outlook}

\begin{problem}[Full Demailly-Semple invariants at order $k = 14$]
\label{prob:ds14}
Determine whether $(E_{14, m}^{\mathrm{GG}}\CE)^{U_{14}}$ on $(\PP^2, D_4)$ has positive leading Euler characteristic (requiring $+3.78\%$ over $\mathcal{C}_{14}^{\mathrm{GG}} \approx 3.8543$, compared with $+4.68\%$ at $k = 4$~\cite{Mer08}), or find a non-abelian subgroup of~$U_{14}$ crossing $\mathcal{C}_{14} > 4$.
\end{problem}

\begin{problem}[Pseudo-algebraic hyperbolicity of $(\PP^2, E + L_\infty)$]
\label{prob:lang-vojta}
Because $D_4 = E + L_\infty$ has two components ($\bar{\kappa}(\PP^2 \setminus D_4) = 2$), $\PP^2 \setminus D_4$ admits no finite morphism to~$\G_m^2$ and sits outside three-component function-field Lang-Vojta theorems~\cite{CZ08,LY19} and two-component invariant $2$-jet bounds ($\deg E \ge 8$~\cite{HWX26}, endpoint $7$; see~\cite{Che04,ElG03,Rou09,Tak96}). Prove that outside a proper Zariski-closed curve $Z \subsetneq \PP^2$ containing the $3$ $\A^1$-lines, $15$ $\G_m$-lines, and $9$ smooth $\G_m$-conics of Theorem~\ref{thm:D}(i), every curve $\nu \colon C \to \PP^2$ satisfies $(2g(C) - 2 + \#\nu^{-1}(D_4)_{\mathrm{red}})/\deg(\nu) \ge \varepsilon_0 > 0$. By Proposition~\ref{prop:unified-5hp}, any $\varepsilon_0 > 0$ valid in large prime characteristic immediately yields $h(R) \ge (\varepsilon_0 / 5) p$ on prime cycles.
\end{problem}

\paragraph{Verification and companion code.}
The paper's explicit finite algebraic and polynomial identities, exact rational Dirichlet Chern ratios, finite-weight integer Hirzebruch-Riemann-Roch evaluations and $10^{-18}$ rational interval brackets, special-curve discriminants, and finite test witnesses (nullspace ranks, mixed-component Cramer determinants, and Sylvester resultants) are verified from scratch by a zero-dependency Python~3 suite (using only standard-library \texttt{int} and \texttt{Fraction} arithmetic) bundled in~\texttt{anc/} and hosted at
\begin{center}
\href{https://github.com/jonashertner/fifteen-derivatives-without-quadrature}{\texttt{https://github.com/jonashertner/fifteen-derivatives-without-quadrature}}\,.
\end{center}
Its four modules are \texttt{verify\us abelian\us invariants.py} (Section~\ref{sec:abelian} and Fa\`a di Bruno pullback), \texttt{verify\us hrr\us k15\us and\us heights.py} (Sections~\ref{sec:hrr-k15}, \ref{sec:linear-height}), \texttt{verify\us moving\us k\us rigidity.py} (Section~\ref{sec:moving-k}), and \texttt{verify\us geometry\us and\us obstructions.py} (Sections~\ref{sec:surface}, \ref{sec:geometry}). Executing \texttt{python3 -B -W error anc/run\us all.py} passes all four suites in under ten seconds with exit status~$0$. All general geometric, cohomological, logarithmic Hasse-Schmidt pullback, ultraproduct transfer, and differential-algebraic deductions rest on the mathematical proofs in Sections~\ref{sec:surface} through~\ref{sec:geometry}.

\newpage
\begingroup
\small
\raggedright

\endgroup

\end{document}